\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.8in,textheight=9in,headsep=.5in,centering]{geometry}
\usepackage[shortlabels]{enumitem}
\setlist[enumerate]{leftmargin=1.8em,topsep=.25em,itemsep=.25em,parsep=.1cm}
\usepackage{needspace,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Odd symmetry of least-energy nodal solutions of the Lane--Emden equation in the disk}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\sect}{\mathcal S}
\newcommand{\norm}[1]{\lVert #1\rVert}

\allowdisplaybreaks[2]
\title[Odd symmetry in the disk]{Odd symmetry of least-energy nodal solutions\\
	of the Lane--Emden equation in the disk}

\author[W. Ao]{Weiwei Ao}
\address{School of Mathematics and Statistics,
	Wuhan University, Wuhan 430072, China.}
\email{wwao@whu.edu.cn}

\author[J. Jin]{Jiaming Jin}
\address{School of Mathematics and Computer Sciences,
	Nanchang University, Nanchang, China.}
\email{jinjiaming@ncu.edu.cn}

\author[M. Zhao]{Mingfeng Zhao}
\address{School of Mathematics, Southwestern University of Finance
	and Economics, Chengdu, China.}
\email{mingfengzhao@swufe.edu.cn}

\date{}

\begin{document}
	\begin{abstract}
		In this paper, we study the symmetry of least-energy nodal solutions
		of the Lane--Emden equation in the unit disk with homogeneous
		Dirichlet boundary conditions. We prove that, for any $p>1$, the nodal line
		of each such solution is a diameter and the solution is odd with
		respect to this diameter. In particular, the least-energy nodal
		solution is unique up to rotation and change of sign.
		For $1<p<2$, we use an $L^3$ Sobolev inequality to estimate the
		number of nodal domains of the sum of a solution and its reflection.
		In every three-dimensional subspace of $H^1_0(B)$ consisting of
		functions even in both variables, we find a nonzero $h$
		for which $\int_B|\nabla h|^2\geq32.55(\int_B|h|^3)^{2/3}$.
		We compare the two nodal energies by testing the equation with
		dilations of the positive part.
	\end{abstract}
	\maketitle
	\setlength{\parskip}{0.2cm}
	
	\section{Introduction}\label{sec:1}
	
	In this paper, we are concerned with least-energy sign-changing
	solutions to the following Lane--Emden equation
	\begin{align}\label{eqn:1-1}
		\begin{cases}
			-\Delta u=|u|^{p-1}u &\textnormal{in } B,\\
			u=0 &\textnormal{on } \partial B,
		\end{cases}
	\end{align}
	where $p>1$ and $B=\{X=(x,y)\in\R^2:|X|<1\}$. Throughout this paper,
	we write $q=p+1$ and $u^\pm=\max\{\pm u,0\}$. Let's define
	\begin{align*}
		f(t)=|t|^{p-1}t
		\qquad\textnormal{and}\qquad
		F(t)=\int_0^t f(s)\dd s=\frac{|t|^q}{q}.
	\end{align*}
	Let $H=B\cap\{x>0\}$ be the right half-disk. For $\Omega=B$ or $H$,
	the energy functional $J_\Omega$ is defined by
	\begin{align*}
		J_\Omega(u)=\int_\Omega\left(\frac12|\nabla u|^2-F(u)\right)\dd X,
		\qquad u\in H^1_0(\Omega).
	\end{align*}
	Both domains are bounded and Lipschitz. Since $2<q<\infty$, the
	planar Sobolev embedding $H^1_0(\Omega)\hookrightarrow L^q(\Omega)$
	makes $J_\Omega$ finite. By Taylor's formula and H\"older's inequality,
	\begin{align*}
		0&\leq\int_\Omega\big(F(u+h)-F(u)-f(u)h\big)\\
		&\leq \frac{q-1}{2}\int_\Omega (|u|+|h|)^{q-2}|h|^2\\
		&\leq \frac{q-1}{2}
		\big(\norm{u}_{L^q(\Omega)}+\norm{h}_{L^q(\Omega)}\big)^{q-2}
		\norm{h}_{L^q(\Omega)}^2 .
	\end{align*}
	The last term is $O(\norm{\nabla h}_{L^2(\Omega)}^2)$ as $h\to0$
	in $H^1_0(\Omega)$. Since $f(u)\in L^{q/(q-1)}(\Omega)$, we obtain
	\begin{align*}
		J_\Omega'(u)h=\int_\Omega\big(\nabla u\cdot\nabla h-f(u)h\big)
		\qquad\textnormal{for all }h\in H^1_0(\Omega).
	\end{align*}
	Hence $J_\Omega'(u)=0$ is the weak Dirichlet equation.
	
	Among all sign-changing solutions of \eqref{eqn:1-1}, we consider
	those with the least energy. More precisely, let's define
	\begin{align*}
		\mathcal N&=\{w\in H^1_0(B):J_B'(w)=0,\ w^+\ne0,\ w^-\ne0\},\\
		c_{\mathrm{nod}}&=\inf_{w\in\mathcal N}J_B(w),\\
		\mathcal M&=\{w\in\mathcal N:J_B(w)=c_{\mathrm{nod}}\}.
	\end{align*}
	
	Each $u\in\mathcal M$ is called a least-energy nodal solution of
	\eqref{eqn:1-1}.
	
	Let $v$ be the positive ground state in $H$, that is,
	a positive solution of least energy to the problem
	\begin{align}\label{eqn:1-2}
		\begin{cases}
			-\Delta v=v^p &\textnormal{in } H,\\
			v=0 &\textnormal{on } \partial H.
		\end{cases}
	\end{align}
	With $v(0,y)=0$ for $|y|<1$, the odd extension $U$ of $v$ across
	the $y$-axis is defined by
	\begin{align*}
		U(x,y)=\operatorname{sgn}(x)\,v(|x|,y)\qquad\textnormal{for all }(x,y)\in B.
	\end{align*}
	By odd reflection, $U$ solves \eqref{eqn:1-1} in $B$.
	A natural question raised by Fazekas, Pacella and Plum~\cite[p.~271]{FPP}
	is whether every least-energy nodal solution of \eqref{eqn:1-1}
	coincides with $U$ up to rotation and change of sign.
	
	Lin~\cite[Theorem~1]{Lin} proved uniqueness of the positive ground
	state for smooth bounded strictly convex domains in $\R^2$.
	Brasco and Franzina~\cite[Theorem~4.5]{BF} treated all bounded
	convex planar domains, including those with corners. In particular,
	$v$ is unique. Chen, Luo, Peng, Zhong and Zhou~\cite[Theorem~1.1]{CLPZZ}
	proved that every positive solution on a smooth bounded convex planar
	domain is a ground state. Bartolucci, Cosentino, Dutta and
	Thizy~\cite[Theorem~1.1]{BCDT} proved uniqueness of the positive
	solution without any smoothness assumption on the boundary. Their
	result applies to $H$. In our proof we only use uniqueness of the
	positive ground state.
	
	Castro, Cossio and Neuberger~\cite{CCN} studied the minimization of
	the energy under separate constraints on the positive and negative
	parts. Bartsch and Weth~\cite[Theorems~1.1 and~1.3]{BW} proved
	existence and showed that every least-energy nodal solution has
	Morse index two and exactly two nodal domains. In the ball,
	Aftalion and Pacella~\cite[Theorem~1.3]{AP} proved that these
	solutions are nonradial and that the nodal line reaches the boundary.
	
	For the second Dirichlet eigenfunction of $-\Delta$, the question
	of whether the nodal line meets the boundary goes back to
	Payne~\cite[Conjecture~5, p.~467]{Payne}. Melas~\cite{Me} proved
	this property for smooth bounded convex domains in the plane.
	Alessandrini~\cite{Al} removed the smoothness assumption.
	For least-energy nodal solutions of the Lane--Emden equation,
	Bobkov and Kolonitskii~\cite{BK} proved the same property on smooth
	bounded Steiner symmetric domains. Grumiau and
	Troestler~\cite[Theorem~7]{GTline} treated convex planar domains of
	class $C^2$ when $p$ is close to $1$.
	
	\Needspace{9\baselineskip}
	The Morse index changes if we minimize only among radial nodal
	solutions in $B$. Let $z_{p,j}$ be the radial solution with $j$
	nodal domains and $z_{p,j}(0)>0$, where $j\geq2$. The radial
	minimizers are $\pm z_{p,2}$~\cite{GI}. For the Morse index $m$
	in the full space $H^1_0(B)$, the results of Gladiali and
	Ianni~\cite{GI} and De Marchis, Ianni and Pacella~\cite[Theorem~1.1]{DIPindex}
	yield, respectively,
	\begin{align*}
		m(z_{p,2})=
		\begin{cases}
			6 &\textnormal{if }p\textnormal{ is sufficiently close to }1,\\
			12 &\textnormal{if }p\textnormal{ is sufficiently large}.
		\end{cases}
	\end{align*}
	For each fixed $j\geq2$, Amadori, De Marchis and
	Ianni~\cite[Theorem~1.1]{ADI} obtained
	$m(z_{p,j})=4j^2-j-2$ for all sufficiently large $p$.
	
	For large $p$, De Marchis, Ianni and Pacella~\cite[Theorem~1.1]{DIPline}
	constructed a solution in $B$ invariant under rotation by $\pi/2$.
	It has two nodal domains and its nodal line meets neither the origin
	nor $\partial B$. Gladiali and Ianni~\cite{GI} minimized the energy
	among nodal solutions even in $y$ and invariant under rotation by
	$2\pi/k$. For $k=4,5$ and large $p$, their minimizers also have two
	nodal domains and an interior nodal line.
	
	For simplicity, we write $u(r,\theta)=u(r\cos\theta,r\sin\theta)$.
	By the result of Bartsch, Weth and Willem~\cite{BWW}, for any
	$u\in\mathcal M$ we can choose the coordinate axes such that
	\begin{align*}
		u(r,-\theta)=u(r,\theta)
		\qquad\textnormal{and}\qquad
		u_\theta(r,\theta)\leq0
		\qquad\textnormal{for } 0<r<1,\quad 0<\theta<\pi.
	\end{align*}
	For $p\geq2$, Pacella and Weth~\cite[Theorem~1.1]{PW} proved
	the same property for solutions of Morse index at most two.
	Gladiali~\cite[Theorem~1.2]{Gl} proved a related result for
	$2\pi/k$-periodic solutions, $k\geq2$. If $p\geq2$ and the Morse
	index in the $2\pi/k$-periodic subspace is at most two, each
	nonradial solution has an axis of symmetry and is strictly monotone
	in $\theta$ on the two adjacent sectors of angle $\pi/k$.
	For the Lane--Emden systems studied by Bonheure, Moreira dos Santos,
	Ramos and Tavares~\cite[Theorem~1.2]{BMRT} on balls and concentric
	annuli, both components of each least-energy nodal solution have
	foliated Schwarz symmetry about a common axis.
	
	With the axes chosen as in~\cite{BWW}, the question in~\cite{FPP}
	amounts to showing that
	\begin{align*}
		u(r,\pi-\theta)=-u(r,\theta)
		\qquad\textnormal{for all } 0<r<1,\quad \theta\in\R.
	\end{align*}
	
	When $p$ is sufficiently close to $1$, Bonheure, Bouchez, Grumiau
	and Van Schaftingen~\cite[Corollary~5.2]{BBGV} proved the above
	identity. Grumiau and Troestler~\cite[Theorem~4.2]{GT} also proved
	uniqueness up to rotation and change of sign. In both papers the
	exponent in the energy functional is $q=p+1\downarrow2$.
	On a square, for $q$ close to $2$ from above, Salort and
	Troestler~\cite[Theorem~2.1]{ST} proved that each least-energy nodal
	solution is odd about one diagonal and even about the other.
	
	Let $J_1$ be the Bessel function of the first kind of order one and
	let $j_{1,1}$ be its first positive zero.
	The function $\Phi_1(r,\theta)=J_1(j_{1,1}r)\cos\theta$ is a second
	Dirichlet eigenfunction of $-\Delta$ on $B$. For $u_p\in\mathcal M$,
	the result of Amadori~\cite[Theorem~1.3]{Am} for the unweighted
	problem with angular period $2\pi$ yields, up to rotation and sign,
	\begin{align*}
		\norm{u_p}_\infty^{p-1}\longrightarrow j_{1,1}^2,\qquad
		\frac{u_p}{\norm{u_p}_\infty}\longrightarrow
		\frac{\Phi_1}{\norm{\Phi_1}_\infty}
		\quad\textnormal{in } C(\overline B)\quad\textnormal{as }p\downarrow1.
	\end{align*}
	
	\Needspace{7\baselineskip}
	For large $p$, Esposito, Musso and Pistoia~\cite{EMP} constructed
	sign-changing solutions with two peaks. For $u_p\in\mathcal M$,
	by Grossi, Grumiau and Pacella~\cite[Theorem~1]{GGP} and Chen,
	Cheng and Zhao~\cite[Theorem~1.2]{CCZ}, respectively, we have
	\begin{align*}
		p\int_B|\nabla u_p|^2\longrightarrow16\pi e
		\qquad\textnormal{and}\qquad
		p\left|\max_B u_p+\min_B u_p\right|=O(1)
		\qquad\textnormal{as }p\longrightarrow\infty.
	\end{align*}
	Together with the Morse index two, these estimates allow us to
	apply the result of Grossi, Grumiau and Pacella~\cite{GGPdisk}.
	If the maximum and minimum points converge to $X^+$ and $X^-$
	along a subsequence, the limit of $p u_p$ away from $X^+$ and
	$X^-$ is odd with respect to the diameter perpendicular to
	$X^+-X^-$. Chen, Li and Zhao~\cite[Theorem~1.1 and Corollary~1.3]{CLZ}
	proved that $u_p$ itself is odd with respect to a diameter and
	unique up to rotation for all sufficiently large $p$.
	
	The following is our main result.
	
	\begin{theorem}\label{thm:1-1}
		Let $p>1$ and let $u$ be any least-energy nodal solution of
		\eqref{eqn:1-1}. Then there exist $A\in SO(2)$ and
		$\sigma\in\{-1,1\}$ such that
		\begin{align*}
			u(X)=\sigma U(AX)\qquad\textnormal{for all } X\in B.
		\end{align*}
		In particular, the nodal line of $u$ in $B$ is an open diameter and
		\begin{align*}
			\mathcal M=\{\sigma U\circ A:\sigma=\pm1,\ A\in SO(2)\},
			\qquad c_{\mathrm{nod}}=2J_H(v)=\frac{p-1}{p+1}\int_H v^{p+1}.
		\end{align*}
	\end{theorem}
	
	In order to prove \textbf{Theorem~\ref{thm:1-1}}, we consider the sum of
	$u$ and its reflection with respect to the $y$-axis. More precisely,
	let's define
	\begin{align*}
		R(x,y)=(-x,y)\qquad\textnormal{and}\qquad W=u+u\circ R.
	\end{align*}
	If $p\geq2$, then $f'(t)=p|t|^{p-1}$ is convex. We shall use
	this property and the Morse index of $u$ to count the nodal
	domains of $W$ in $H$. For $1<p<2$ we have
	\begin{align*}
		(f')''(t)=p(p-1)(p-2)t^{p-3}<0\qquad\textnormal{for all }t>0.
	\end{align*}
	In this case our argument depends on the following Sobolev inequality.
	
	\begin{theorem}\label{thm:1-2}
		Let $V$ be a three-dimensional real subspace of $H^1_0(B)$.
		If each function in $V$ is even in both $x$ and $y$, then there
		exists $h\in V\setminus\{0\}$ such that
		\begin{align}\label{eqn:1-3}
			\int_B|\nabla h|^2\geq32.55\left(\int_B|h|^3\right)^{2/3}.
		\end{align}
	\end{theorem}
	
	For $1<p<2$, we have $2<q<3$ and
	$\norm{h}_q^2\leq\pi^{2/q-2/3}\norm{h}_3^2$, where the norms are
	taken on $B$. If $W$ has at least three nodal domains in $H$,
	we shall construct a space $V$ as above on which
	\begin{align*}
		\int_B|\nabla h|^2\leq32.545\left(\int_B |h|^3\right)^{2/3}
		\qquad\textnormal{for all }h\in V.
	\end{align*}
	Since $32.545<32.55$, this contradicts \eqref{eqn:1-3}.
	
	In \textbf{Sections~\ref{sec:2} and~\ref{sec:3}}, we study the energy
	and angular monotonicity of $u$ and construct $V$ from the nodal
	domains of $W$. To prove \textbf{Theorem~\ref{thm:1-2}}, we write
	\begin{align*}
		h(r,\theta)=b_0(r)+\sqrt2\sum_{k\geq1}b_k(r)\cos(2k\theta).
	\end{align*}
	In \textbf{Section~\ref{sec:4}}, we estimate the $L^3$ norm on each
	circle. The radial estimates in \textbf{Sections~\ref{sec:5} and~\ref{sec:6}}
	require two conditions,
	\begin{align*}
		\int_0^1 b_0^3 r\dd r=\int_0^1 b_1^3 r\dd r=0 .
	\end{align*}
	Since $\dim V=3$, the Borsuk--Ulam theorem allows us to choose a
	nonzero $h\in V$ satisfying both conditions. In \textbf{Section~\ref{sec:7}},
	we show that $W$ has exactly two nodal domains in $H$ if $W\not\equiv0$.
	
	Suppose that $u$ has no diameter of odd symmetry. In
	\textbf{Section~\ref{sec:8}}, we show that $u>0$ in $H$ after a suitable choice
	of the axes and the sign of $u$. By rotating the line of reflection
	in \textbf{Section~\ref{sec:9}}, we prove that for $\pi/2<\theta<\pi$ and
	$0<r_1<r_2<1$,
	\begin{align*}
		u(r_1,\theta)<0\quad\Longrightarrow\quad u(r_2,\theta)\leq0.
	\end{align*}
	In \textbf{Section~\ref{sec:10}}, we use this property to test the equation
	with $u^+(X/t)$, where $0<t<1$ and $u^+$ is extended by zero.
	Together with the Pohozaev identity on $B$, the resulting estimate
	implies
	\begin{align*}
		\int_B(u^+)^q>\int_B(u^-)^q.
	\end{align*}
	This contradicts the energy comparison in \textbf{Section~\ref{sec:2}}.
	
	All finite decimals in this paper denote exact rational numbers.
	
	\section{Energy and angular monotonicity}\label{sec:2}
	
	We write $\norm{\cdot}_s=\norm{\cdot}_{L^s(B)}$ unless we specify
	another measure. A nodal domain of a continuous function $w$ on $B$
	is a connected component of $\{X\in B:w(X)\ne0\}$. We denote the
	number of components of a subset $E$ by $N(E)$.
	
	We shall use the invariance of $\mathcal M$ under rotations and
	changes of sign. For $A\in SO(2)$ and $\sigma=\pm1$, let's define
	$T_{\sigma,A}w(X)=\sigma w(AX)$. Since $AB=B$, this map preserves
	$C_c^\infty(B)$ and extends to $H^1_0(B)$ by density. By the chain
	rule and $Y=AX$, we have
	\begin{align}\label{eqn:2-1}
		\nabla(T_{\sigma,A}w)(X)&=\sigma A^T\nabla w(AX),\qquad
		J_B(T_{\sigma,A}w)=J_B(w),\notag\\
		J_B'(T_{\sigma,A}w)\varphi
		&=J_B'(w)(\sigma\varphi\circ A^{-1})
		\qquad\textnormal{for all }\varphi\in H^1_0(B).
	\end{align}
	Here $A^TA=I_2$, $|\det A|=1$ and $f(\sigma t)=\sigma f(t)$.
	In particular, the change of variables in the derivative reads
	\begin{align*}
		J_B'(T_{\sigma,A}w)\varphi
		=\sigma\int_B\big(\nabla w(Y)\cdot A\nabla\varphi(A^{-1}Y)
		-f(w(Y))\varphi(A^{-1}Y)\big)\dd Y .
	\end{align*}
	Since $(T_{1,A}w)^\pm=w^\pm\circ A$ and
	$(T_{-1,A}w)^\pm=w^\mp\circ A$, the map $T_{\sigma,A}$
	preserves the property of changing sign. Its inverse is $T_{\sigma,A^{-1}}$, so it
	maps $\mathcal N$ and $\mathcal M$ onto themselves.
	
	We recall the variational result that we need. Let's define
	\begin{align*}
		\mathcal D=\left\{w\in H^1_0(B):w^\pm\ne0,\
		\int_B|\nabla w^\pm|^2=\int_B(w^\pm)^q\right\}.
	\end{align*}
	The two equalities follow for $w\in\mathcal N$ by testing
	\eqref{eqn:1-1} with $w^+$ and $-w^-$. To apply
	Bartsch and Weth~\cite[(1.3), Theorems~1.1 and~1.3]{BW}, we note that
	$q>2$ is finite, $f\in C^1(\R)$, $f'(0)=0$ and
	\begin{align*}
		f'(t)-\frac{f(t)}t&=(p-1)|t|^{p-1}>0,\qquad
		tf(t)=qF(t)>0\qquad\textnormal{for }t\ne0.
	\end{align*}
	The growth $|f'(t)|=(q-1)|t|^{q-2}$ is subcritical in dimension two.
	The eigenvalue condition at $0$ follows from the Poincar\'e inequality,
	\begin{align*}
		\lambda_2(-\Delta-f'(0);B)=\lambda_2(-\Delta;B)
		\geq\lambda_1(-\Delta;B)>0.
	\end{align*}
	By the assertion following (1.3) in~\cite{BW}, the infimum of $J_B$
	on $\mathcal D$ is attained by a solution $u_0\in\mathcal N$.
	Since $\mathcal N\subset\mathcal D$, we have
	\begin{align}\label{eqn:2-2}
		\inf_{\mathcal D}J_B\leq c_{\mathrm{nod}}\leq
		J_B(u_0)=\inf_{\mathcal D}J_B.
	\end{align}
	In particular, $\mathcal M\ne\varnothing$ and each $u\in\mathcal M$
	is a minimizer on $\mathcal D$. By~\cite[Theorem~1.3]{BW}, each
	such $u$ has Morse index two and exactly two nodal domains.
	
	We record the regularity of any weak solution $u$ of \eqref{eqn:1-1}.
	By the planar Sobolev embedding, $u\in L^s(B)$ for every finite
	$s\geq1$. Hence $f(u)\in L^s(B)$ and the Dirichlet estimates
	imply $u\in W^{2,s}(B)$ for $1<s<\infty$.
	For $0<\gamma<\min\{1,p-1\}$ and $s>2/(1-\gamma)$, we have
	\begin{align*}
		W^{2,s}(B)\hookrightarrow C^{1,\gamma}(\overline B),\qquad
		\nabla f(u)=p|u|^{p-1}\nabla u\in C^{0,\gamma}(\overline B).
	\end{align*}
	The boundary Schauder estimates imply $u\in C^{3,\gamma}(\overline B)$.
	
	Fix $u\in\mathcal M$. The bilinear form of the linearized equation
	and its quadratic form are defined by
	\begin{align*}
		\mathfrak a(h,k)&=\int_B\big(\nabla h\cdot\nabla k-f'(u)hk\big),\qquad
		Q(h)=\mathfrak a(h,h),\qquad h,k\in H^1_0(B).
	\end{align*}
	Let's define $Y=\operatorname{span}\{u^+,u^-\}$ and
	$Z=\{h\in H^1_0(B):\mathfrak a(h,u^+)=\mathfrak a(h,u^-)=0\}$.
	Since $u\in\mathcal D$ and $\nabla u^+\cdot\nabla u^-=0$ a.e., we have
	\begin{align*}
		\mathfrak a(u^+,u^-)&=0,\qquad
		Q(u^\pm)=\int_B|\nabla u^\pm|^2-p\int_B(u^\pm)^q
		=-(p-1)\int_B(u^\pm)^q<0 .
	\end{align*}
	Hence $Q$ is negative definite on $Y$ and $Y\cap Z=\{0\}$. For each
	$k\in H^1_0(B)$ we have
	\begin{align*}
		k-\sum_{\sigma\in\{+,-\}}
		\frac{\mathfrak a(k,u^\sigma)}{Q(u^\sigma)}u^\sigma\in Z,
		\qquad H^1_0(B)=Y\oplus Z .
	\end{align*}
	We claim that
	\begin{align}\label{eqn:2-3}
		\operatorname{codim}Z=2,\quad Q|_Z\geq0,\quad
		h\in Z,\ Q(h)=0\quad\Longrightarrow\quad -\Delta h=f'(u)h .
	\end{align}
	Indeed, $\dim Y=2$. If $Q(z)<0$ for some $z\in Z$, then
	$Q(y+tz)=Q(y)+t^2Q(z)$ is negative for every nonzero $y+tz$
	in $Y\oplus\R z$. This contradicts the Morse index two.
	For $h\in Z$ with $Q(h)=0$ we obtain
	\begin{align*}
		0\leq Q(h+tz)=2t\mathfrak a(h,z)+t^2Q(z)
		\qquad\textnormal{for all }z\in Z,\quad t\in\R .
	\end{align*}
	The linear coefficient must vanish. Since $\mathfrak a(h,y)=0$
	also for $y\in Y$, we have $\mathfrak a(h,k)=0$ for every
	$k\in H^1_0(B)$, which proves \eqref{eqn:2-3}.
	
	The two constraints and \eqref{eqn:2-2} imply
	\begin{align}
		M_\pm&:=\int_B(u^\pm)^q=\int_B|\nabla u^\pm|^2,\label{eqn:2-4}\\
		c_{\mathrm{nod}}&=J_B(u)=\left(\frac12-\frac1q\right)(M_++M_-).
		\label{eqn:2-5}
	\end{align}
	For the half-disk, let's define
	\begin{align*}
		S_H=\inf_{0\ne w\in H^1_0(H)}
		\frac{\int_H|\nabla w|^2}{(\int_H|w|^q)^{2/q}},
		\qquad M_H=S_H^{q/(q-2)} .
	\end{align*}
	Since $H$ is bounded and $2<q<\infty$, the Rellich theorem
	yields the compact embedding $H^1_0(H)\hookrightarrow L^q(H)$.
	Hence $H$ satisfies the compactness assumption in
	Brasco and Franzina~\cite[\S2.3, (2.4) and Proposition~2.3]{BF}.
	Their characterization of the first $q$-eigenvalue yields a
	nonnegative minimizer $w$ with
	\begin{align*}
		\int_H w^q=1,\qquad \int_H|\nabla w|^2=S_H>0,\qquad
		-\Delta w=S_H w^{q-1}.
	\end{align*}
	The normalization for \eqref{eqn:1-2} is
	\begin{align*}
		v=S_H^{1/(q-2)}w,\quad
		-\Delta v=S_H^{(q-1)/(q-2)}w^{q-1}=v^p,\quad
		\int_H|\nabla v|^2=\int_H v^q=M_H.
	\end{align*}
	Let $v_0\in H^1_0(B)$ be the zero extension of $v$. Since
	$U=v_0-v_0\circ R$ and $(\varphi-\varphi\circ R)|_H$ has zero
	trace on $\partial H$, for $\varphi\in C_c^\infty(B)$ we have
	\begin{align*}
		\int_B\nabla U\cdot\nabla\varphi
		&=\int_H\nabla v\cdot\nabla(\varphi-\varphi\circ R)
		=\int_H v^p(\varphi-\varphi\circ R)=\int_B f(U)\varphi .
	\end{align*}
	By density, $U$ is a weak solution in $B$. The regularity above
	implies $U\in C^{3,\gamma}(\overline B)$. Since $v=U|_H\geq0$,
	$-\Delta v=v^p\geq0$ and $\int_H v^q=M_H>0$, the strong maximum
	principle implies $v>0$ in $H$. In particular, $U\in\mathcal N$.
	Testing \eqref{eqn:1-2} for any positive solution $\psi$ with $\psi$
	itself, we obtain $\int_H|\nabla\psi|^2=\int_H\psi^q$. Hence
	\begin{align*}
		S_H\leq\frac{\int_H|\nabla\psi|^2}{(\int_H\psi^q)^{2/q}}
		=\left(\int_H\psi^q\right)^{1-2/q},
		\qquad J_H(\psi)\geq\frac{q-2}{2q}M_H=J_H(v).
	\end{align*}
	Since $H$ is bounded, convex and planar, the positive minimizer
	with $\int_H w^q=1$ is unique by~\cite[Theorem~4.5]{BF}.
	If $\psi$ has the same energy as $v$, then
	$\int_H\psi^q=M_H$ and $\psi/M_H^{1/q}$ is also a minimizer of norm one.
	Hence $\psi=v$.
	
	\begin{lemma}\label{lem:2-1}
		For every $u\in\mathcal M$, we have
		\begin{align}\label{eqn:2-6}
			M_++M_-\leq2M_H.
		\end{align}
		If $u>0$ in $H$, then
		\begin{align}\label{eqn:2-7}
			M_+\leq M_H\leq M_-.
		\end{align}
	\end{lemma}
	
	\begin{proof}
		Since $U\in\mathcal N$ and $J_B(U)=2J_H(v)=(q-2)M_H/q$,
		by \eqref{eqn:2-5} we have
		\begin{align*}
			M_++M_-=\frac{2q}{q-2}c_{\mathrm{nod}}
			\leq\frac{2q}{q-2}J_B(U)=2M_H.
		\end{align*}
		If $u>0$ in $H$, then $u^-=0$ there. Since the two traces of
		$u^-$ on $x=0$ agree, $w_-=(u^-\circ R)|_H\in H^1_0(H)$.
		Hence
		\begin{align*}
			S_H\leq\frac{\int_H|\nabla w_-|^2}{(\int_H w_-^q)^{2/q}}
			=M_-^{1-2/q},
			\qquad M_+\leq2M_H-M_-\leq M_H .
		\end{align*}
		This proves \eqref{eqn:2-7}.
	\end{proof}
	
	By \eqref{eqn:2-2} and the symmetry result of Bartsch, Weth and
	Willem~\cite{BWW} (see also~\cite[Theorem~4.3]{VW}), we may rotate
	the axes so that $u(r,-\theta)=u(r,\theta)$ and $u_\theta\leq0$
	for $0<\theta<\pi$. We need strict inequalities both inside the disk
	and on its boundary. Let $\nu$ be the outward unit normal to
	$\partial B$. Let's define
	\begin{align*}
		g(\theta)=-\partial_\nu u(1,\theta)=-u_r(1,\theta),\qquad a=-u_\theta,\qquad
		\partial_\theta=x\partial_y-y\partial_x.
	\end{align*}
	Since $u$ is nonradial by~\cite[Theorem~1.3]{AP}, $a\geq0$ and
	$a\not\equiv0$ in $B\cap\{y>0\}$. We have
	\begin{align*}
		[\Delta,\partial_\theta]u&=2u_{xy}-2u_{yx}=0,\\
		-\Delta a&=p|u|^{p-1}a\geq0,\qquad a(1,\theta)=0 .
	\end{align*}
	By the strong maximum principle and the Hopf lemma,
	\begin{align}\label{eqn:2-8}
		u_\theta(r,\theta)<0,\qquad g'(\theta)=a_r(1,\theta)<0
		\qquad\textnormal{for }0<r<1,\quad 0<\theta<\pi.
	\end{align}
	Since $u(r,\theta)=u(r,\arccos(\cos\theta))$, we obtain
	\begin{align}\label{eqn:2-9}
		\operatorname{sgn}\big(u(r,\theta)-u(r,\varphi)\big)
		=\operatorname{sgn}(\cos\theta-\cos\varphi)
		\qquad\textnormal{for }0<r<1.
	\end{align}
	
	\section{Reflections and nodal domains}\label{sec:3}
	
	Let $u\in\mathcal M$ have the orientation in \eqref{eqn:2-8}.
	For $\pi/2\leq\beta<\pi$, let's define
	\begin{align*}
		R_\beta(r,\theta)=(r,2\beta-\theta),\qquad W_\beta=u+u\circ R_\beta,
		\qquad R_{\pi/2}=R,\quad W_{\pi/2}=W .
	\end{align*}
	The map $R_\beta$ is the reflection about the diameter of angle $\beta$.
	If $W_\beta\equiv0$, then $u$ vanishes on that diameter. For
	$\pi/2<\beta<\pi$ this is impossible, since
	\begin{align*}
		\cos(\beta-\pi)=-\cos\beta>\cos\beta
		\quad\Longrightarrow\quad u(r,\beta-\pi)>u(r,\beta)
		\qquad (0<r<1)
	\end{align*}
	by \eqref{eqn:2-9}. To prove $W\equiv0$, it therefore suffices
	to rule out the following assumption.
	\begin{align}\label{eqn:3-1}
		W_\beta\not\equiv0\qquad\textnormal{for every }\pi/2\leq\beta<\pi.
	\end{align}
	In the rest of this section we assume that \eqref{eqn:3-1} holds.
	
	For any fixed $\beta$, let's define $s=u$, $t=-u\circ R_\beta$
	and $d=s-t=W_\beta$. Since $f$ is odd, we have
	\begin{align*}
		-\Delta t&=-f(u\circ R_\beta)=f(t),\\
		-\Delta d&=f(s)-f(t)
		=d\int_0^1 f'\big(t+\xi(s-t)\big)\dd\xi=:c_\beta d.
	\end{align*}
	In particular,
	\begin{align}\label{eqn:3-2}
		L_\beta d=0,\qquad L_\beta=-\Delta-c_\beta,\qquad
		0\leq c_\beta\leq p\norm{u}_\infty^{p-1}=:P_0.
	\end{align}
	
	We record the regularity of $c_\beta$ for use in
	\textbf{Lemma~\ref{lem:3-2}}. Let $M=\norm{u}_\infty$,
	$L=\norm{\nabla u}_\infty$ and $v_{\beta,\xi}=t+\xi d=\xi s+(1-\xi)t$.
	Since $R_\beta$ is an isometry and $B$ is convex, for
	$X,Y\in B$ and $0\leq\xi\leq1$ we have
	\begin{align*}
		|v_{\beta,\xi}(X)|&\leq M,\\
		|v_{\beta,\xi}(X)-v_{\beta,\xi}(Y)|
		&\leq \xi L|X-Y|+(1-\xi)L|R_\beta X-R_\beta Y|=L|X-Y|.
	\end{align*}
	For $1<p<2$ and $a\geq b\geq0$, subadditivity yields
	$a^{p-1}=(b+(a-b))^{p-1}\leq b^{p-1}+(a-b)^{p-1}$.
	For $p\geq2$ and $0\leq b\leq a\leq M$, the mean value theorem
	yields $a^{p-1}-b^{p-1}\leq(p-1)M^{p-2}(a-b)$.
	Since $\big||v_{\beta,\xi}(X)|-|v_{\beta,\xi}(Y)|\big|\leq L|X-Y|$ uniformly
	in $\xi$, these two bounds imply
	\begin{align*}
		|c_\beta(X)-c_\beta(Y)|
		&\leq p\int_0^1\left||v_{\beta,\xi}(X)|^{p-1}-|v_{\beta,\xi}(Y)|^{p-1}\right|\dd\xi\\
		&\leq
		\begin{cases}
			pL^{p-1}|X-Y|^{p-1} &\textnormal{if }1<p<2,\\
			p(p-1)M^{p-2}L|X-Y| &\textnormal{if }p\geq2 .
		\end{cases}
	\end{align*}
	
	We shall use the following lemma to test \eqref{eqn:3-2} on one
	nodal domain at a time.
	
	\begin{lemma}\label{lem:3-1}
		Let $D$ be a nodal domain of $d$ and $h=|d|\ind_D$, where
		$\ind_D$ is the characteristic function of $D$.
		Then $h\in H^1_0(B)$, $h|_D\in H^1_0(D)$ and
		\begin{align}\label{eqn:3-3}
			\int_B|\nabla h|^2=\int_B c_\beta h^2,\qquad
			\langle L_\beta h,\varphi\rangle\leq0
			\quad\textnormal{for } 0\leq\varphi\in H^1_0(B).
		\end{align}
	\end{lemma}
	
	\begin{proof}
		Let $\sigma$ be the sign of $d$ in $D$.
		If $X\in D$, $Y\in B\setminus D$ and $Z\in[X,Y]\cap\partial D$,
		then $d(Z)=0$, which implies that
		\begin{align*}
			|h(X)-h(Y)|=|d(X)-d(Z)|
			\leq \norm{\nabla d}_\infty|X-Y|.
		\end{align*}
		It follows that $h$ is Lipschitz continuous and
		$\nabla h=\sigma\ind_D\nabla d$ a.e. in $B$.
		For any $\eps>0$, we have
		\begin{align*}
			h_\eps&=(h-\eps)^+,\qquad \operatorname{supp}h_\eps\Subset D,\\
			\norm{h-h_\eps}_{H^1(B)}^2
			&\leq\pi\eps^2+\int_{\{0<h\leq\eps\}}|\nabla h|^2\longrightarrow0.
		\end{align*}
		Indeed, $d=0$ on $\partial D$, including $\partial D\cap\partial B$.
		Each $h_\eps$ can therefore be approximated in $H^1$ by mollifications
		supported in $D$. This proves both assertions about the zero traces.
		
		Let's define $\chi_\eps=\min\{h/\eps,1\}$ and let
		$0\leq\varphi\in H^1_0(B)$. Since $\chi_\eps$ is Lipschitz,
		$\chi_\eps\varphi\in H^1_0(B)$ and
		\begin{align*}
			\nabla(\chi_\eps\varphi)=\chi_\eps\nabla\varphi+
			\eps^{-1}\varphi\ind_{\{0<h<\eps\}}\nabla h .
		\end{align*}
		By taking $\sigma h$ and
		$\sigma\chi_\eps\varphi$ as test functions in \eqref{eqn:3-2}, we have
		\begin{align*}
			0&=\langle L_\beta d,\sigma h\rangle
			=\int_B(|\nabla h|^2-c_\beta h^2),\\
			0&=\langle L_\beta d,\sigma\chi_\eps\varphi\rangle
			=\int_D\chi_\eps(\nabla h\cdot\nabla\varphi-c_\beta h\varphi)
			+\frac1\eps\int_{\{0<h<\eps\}}\varphi|\nabla h|^2.
		\end{align*}
		Since $\chi_\eps\longrightarrow1$ on $D$ and $0\leq\chi_\eps\leq1$,
		the integral over $D$ tends to $\langle L_\beta h,\varphi\rangle$
		by dominated convergence. The last term is nonnegative, so
		$\langle L_\beta h,\varphi\rangle\leq0$.
	\end{proof}
	
	For both $\theta$ and $2\beta-\theta$ to belong to $(0,\pi)$, it is
	necessary and sufficient that $2\beta-\pi<\theta<\pi$.
	Let's define the sector
	$\sect_\beta=\{(r,\theta):0<r<1,\ 2\beta-\pi<\theta<\pi\}$.
	
	\begin{lemma}\label{lem:3-2}
		If $W_\beta$ changes sign in $\sect_\beta$, then no nodal domain of
		$W_\beta$ in $B$ is contained in $\sect_\beta$.
	\end{lemma}
	
	\begin{proof}
		Let's define $z=-\partial_\theta(s+t)$ and
		$\mathcal E=d(f(s)+f(t))-2(F(s)-F(t))$. By \eqref{eqn:2-8}, we have
		\begin{align*}
			z|_{\partial B}=0,\qquad
			z=-u_\theta(r,\theta)-u_\theta(r,2\beta-\theta)>0
			\quad\textnormal{in }\sect_\beta.
		\end{align*}
		Since $\partial_\theta$ commutes with $\Delta$, we have
		$-\Delta z=-\partial_\theta(f(s)+f(t))$. Using $c_\beta d=f(s)-f(t)$,
		we can compute $dL_\beta z$ without differentiating $c_\beta$. In fact,
		\begin{align}
			dL_\beta z
			&=-d\,\partial_\theta(f(s)+f(t))+(f(s)-f(t))(s_\theta+t_\theta)\notag\\
			&=-\partial_\theta[d(f(s)+f(t))]+2f(s)s_\theta-2f(t)t_\theta\notag\\
			&=-\partial_\theta\mathcal E.\label{eqn:3-4}
		\end{align}
		
		If the assertion were not true, there would exist a nodal domain
		$D$ of $d$ in $B$ such that $D\subset\sect_\beta$.
		Let $h=|d|\ind_D$ and let $\sigma$ be the sign of $d$ in $D$.
		To integrate \eqref{eqn:3-4} over $D$, we use the identity
		\begin{align*}
			F(s)-F(t)&=d\int_0^1f(t+\xi d)\dd\xi,\\
			G:=\mathcal E\ind_D
			&=\sigma h\left(f(s)+f(t)-2\int_0^1 f(t+\xi d)\dd\xi\right).
		\end{align*}
		The factor in parentheses is $C^1$ on $\overline B$, since $f\in C^1(\R)$.
		By \textbf{Lemma~\ref{lem:3-1}} and the product rule,
		$G\in H^1_0(B)$ and $\nabla G=\ind_D\nabla\mathcal E$ a.e.
		With $X^\perp=(-y,x)$, integration by parts on $B$ yields
		\begin{align*}
			\int_D\partial_\theta\mathcal E\dd X
			=\int_B X^\perp\cdot\nabla G\dd X
			=-\int_B G\operatorname{div}X^\perp\dd X=0 .
		\end{align*}
		Since $z=z^+$ in $D$ and $h=\nabla h=0$ a.e. outside $D$,
		by \eqref{eqn:3-4} and integration by parts we obtain
		\begin{align*}
			\langle L_\beta h,z^+\rangle
			=\langle L_\beta h,z\rangle=\sigma\int_D d L_\beta z
			=-\sigma\int_D\partial_\theta\mathcal E=0.
		\end{align*}
		For any $0\leq\varphi\in C_c^\infty(\sect_\beta)$, there exists
		$C>0$ such that $\varphi\leq Cz^+$, since $z>0$ on
		$\operatorname{supp}\varphi$. Since $z^+\in H^1_0(B)$, we can apply
		\eqref{eqn:3-3} to both $\varphi$ and $Cz^+-\varphi$. We obtain
		\begin{align*}
			0=C\langle L_\beta h,z^+\rangle\leq\langle L_\beta h,\varphi\rangle\leq0.
		\end{align*}
		It follows that $-\Delta h=c_\beta h\geq0$ weakly in $\sect_\beta$.
		Since $h$ is Lipschitz, the estimate after \eqref{eqn:3-2} implies
		$c_\beta h\in C^{0,\gamma}_{\mathrm{loc}}(\sect_\beta)$ for
		$0<\gamma<\min\{1,p-1\}$. By the interior Schauder estimates,
		$h\in C^{2,\gamma}_{\mathrm{loc}}(\sect_\beta)$.
		Since $h>0$ in $D$, the strong maximum principle implies that
		$h>0$ in $\sect_\beta$. On the other hand, $d$ changes sign in
		$\sect_\beta$, so there exists a point $X\in\sect_\beta$ such that
		$\sigma d(X)<0$. Then $h(X)=0$, a contradiction.
	\end{proof}
	
	For $\beta=\pi/2$, we write $W=W_{\pi/2}$ and $c=c_{\pi/2}$.
	Let $I=(0,\pi/2)$. For $\theta\in\R$, the functions $b$ and $D$
	are defined by
	\begin{align*}
		b(\theta)=-W_r(1,\theta)=g(\theta)+g(\pi-\theta),\qquad
		D(\theta)=g(\theta)^2-g(\pi-\theta)^2.
	\end{align*}
	Since $g$ is even and $2\pi$-periodic, we have $b(-\theta)=b(\theta)$.
	
	\begin{proposition}\label{prop:3-1}
		If \eqref{eqn:3-1} holds, then $b$ changes sign in $I$.
		In particular, $W$ changes sign in $B\cap\{x>0,\ y>0\}$.
	\end{proposition}
	
	\begin{proof}
		Let's define $Y=u_x\nabla u-e_1(|\nabla u|^2/2-F(u))$, where
		$e_1=(1,0)$. By \eqref{eqn:1-1}, a direct computation yields
		\begin{align*}
			\operatorname{div}Y
			&=\nabla u_x\cdot\nabla u+u_x\Delta u
			-\tfrac12\partial_x|\nabla u|^2+f(u)u_x=0,\\
			\nabla u|_{\partial B}&=-gX,\qquad
			Y\cdot X|_{\partial B}=xg^2-\tfrac12 xg^2=\tfrac12 xg^2.
		\end{align*}
		Since $u(x,y)=u(x,-y)$, by the divergence theorem we have
		\begin{align}\label{eqn:3-5}
			0=\int_B\operatorname{div}Y=\frac12\int_{\partial B}xg^2\dd S
			=\int_I\cos\theta\, D(\theta)\dd\theta.
		\end{align}
		
		We claim that $b\not\equiv0$ on $I$. Otherwise, since $b$ is
		continuous and $b(-\theta)=b(\theta)=b(\pi-\theta)$, we have
		$W=\partial_\nu W=0$ on $\partial B$. Let $\widetilde W$ and
		$\widetilde c$ be the zero extensions to $\R^2$. For
		$\varphi\in C_c^\infty(\R^2)$, integration by parts yields
		\begin{align*}
			\int_{\R^2}\widetilde W(-\Delta\varphi-\widetilde c\,\varphi)
			=\int_{\partial B}(\varphi\partial_\nu W-W\partial_\nu\varphi)\dd S=0.
		\end{align*}
		Since $-\Delta\widetilde W=\widetilde c\,\widetilde W$ and the
		right hand side is bounded, $\widetilde W\in H^2_{\mathrm{loc}}(\R^2)$.
		The potential $\widetilde c$ is bounded and $\widetilde W=0$
		on $\R^2\setminus\overline B$. By unique continuation~\cite{Ar},
		$W\equiv0$ in $B$, contrary to \eqref{eqn:3-1}.
		
		For all $\theta\in I$, we have $\theta<\pi-\theta$. By
		\eqref{eqn:2-8} and \eqref{eqn:3-5}, we obtain
		\begin{align}
			0&=\int_I\underbrace{\cos\theta\,\big(g(\theta)-g(\pi-\theta)\big)}
			_{>0}b(\theta)\dd\theta,
			&\inf_I b&<0<\sup_I b.\label{eqn:3-6}
		\end{align}
		Since $W(1-\delta,\theta)=\delta b(\theta)+O(\delta^2)$ as
		$\delta\downarrow0$, $W$ changes sign in the upper right quadrant.
	\end{proof}
	
	By \textbf{Proposition~\ref{prop:3-1}}, we may apply \textbf{Lemma~\ref{lem:3-2}}
	with $\beta=\pi/2$. We use this fact to construct even test functions
	from the nodal domains of $W$.
	
	\begin{lemma}\label{lem:3-3}
		Let $m$ be a positive integer. If $N(\{W\ne0\}\cap H)\geq m$,
		then there exists an $m$-dimensional
		real subspace $V$ of $H^1_0(B)$ such that every $h\in V$ is even
		in both variables, vanishes a.e. on $\{W=0\}$ and satisfies
		\begin{align}\label{eqn:3-7}
			\int_B|\nabla h|^2=\int_B ch^2\qquad\textnormal{for all }h\in V.
		\end{align}
	\end{lemma}
	
	\begin{proof}
		Let $D$ be any nodal domain of $W$ in $B$ and let
		$S(x,y)=(x,-y)$. Since $\sect_{\pi/2}=B\cap\{y>0\}$, by
		\textbf{Lemma~\ref{lem:3-2}} we have $D\not\subset\{y>0\}$.
		Since $W\circ S=W$, the same assertion holds for $SD$.
		It follows that
		\begin{align*}
			D\cap\{y=0\}\ne\varnothing,\qquad D\cap SD\ne\varnothing,\qquad SD=D.
		\end{align*}
		
		We claim that $D\cap H$ is connected whenever it is nonempty.
		Let $\gamma(t)=(x(t),y(t))$ be a path in $D$ joining two points
		of $D\cap H$, $0\leq t\leq1$. Since $W\circ R=W$, the path
		$\gamma_0(t)=(|x(t)|,y(t))$ lies in $\{W\ne0\}$. It starts in
		$D$ and hence lies in $D$. For small $\eps>0$ we have
		\begin{align*}
			\gamma_\eps(t)=(\max\{|x(t)|,\eps\},y(t))\in D\cap H.
		\end{align*}
		Indeed, we may choose $\eps$ smaller than $x(0)$ and $x(1)$ so that
		$\norm{\gamma_\eps-\gamma_0}_\infty\leq\eps<
		\operatorname{dist}(\gamma_0([0,1]),D^c)$.
		Then $\gamma_\eps$ joins the same two points in $D\cap H$,
		which proves the claim.
		
		We can now choose nodal domains $D_1,\ldots,D_m$ of $W$ such that
		$D_i\cap H$, $1\leq i\leq m$, are distinct components of
		$\{W\ne0\}\cap H$. Let's define
		\begin{align*}
			A_i=D_i\cup RD_i,\qquad h_i=W\ind_{A_i},\qquad
			V=\operatorname{span}\{h_1,\ldots,h_m\}.
		\end{align*}
		Since $SA_i=RA_i=A_i$, each $h_i$ is even in both variables.
		If $RD_j\ne D_j$, then the two domains are disjoint. Hence $D_j$
		misses the axis $x=0$ and lies in $H$, so $RD_j\cap H=\varnothing$.
		Hence $D_i\ne RD_j$ for $i\ne j$ and $A_i\cap A_j=\varnothing$.
		Since $h_i=W$ on $D_i$, the functions $h_1,\ldots,h_m$ are
		linearly independent. By \textbf{Lemma~\ref{lem:3-1}}, we have
		$h_i\in H^1_0(B)$ for all $1\leq i\leq m$ and
		\begin{equation*}
			\int_B\left|\nabla\sum_i a_i h_i\right|^2
			=\sum_i a_i^2\int_B|\nabla h_i|^2
			=\sum_i a_i^2\int_B ch_i^2
			=\int_B c\left(\sum_i a_i h_i\right)^2.\qedhere
		\end{equation*}
	\end{proof}
	
	\section{An inequality on the circle}\label{sec:4}
	
	In order to prove \textbf{Theorem~\ref{thm:1-2}}, we shall estimate the
	$L^3$ norm of a function on each circle in the disk. In this section
	$\dd\sigma=\dd\theta/(2\pi)$ and $\norm{\cdot}_s$ denotes the norm
	in $L^s(\sigma)$.
	
	For $k=0,1,2,\ldots$, the numbers $w_k$ are defined by
	\begin{align}\label{eqn:4-1}
		w_0=1,\qquad w_1=\frac{16}7,\qquad w_2=2,\qquad
		w_k=\frac{7k-1}{6}\quad\textnormal{for }k\geq3.
	\end{align}
	For comparison, the coefficient of $b_2^2$ in the fractional Sobolev
	inequality on the circle~\cite{Beckner,DZ} is
	$\Gamma(1/3)\Gamma(8/3)/(\Gamma(2/3)\Gamma(7/3))=5/2$.
	The estimate for the radial coefficient of $\cos(4\theta)$ in
	\textbf{Section~\ref{sec:6}} requires the smaller weight $w_2=2$.
	We use the following normalization throughout this section.
	\begin{align*}
		\widehat G(j)&=\int_0^{2\pi} G(\theta)e^{-ij\theta}\dd\sigma,\qquad
		(K*G)(\theta)=\int_0^{2\pi}K(\theta-\varphi)G(\varphi)
		\frac{\dd\varphi}{2\pi},\\
		\langle G,H\rangle&=\int_0^{2\pi}G\overline H\dd\sigma.
	\end{align*}
	
	\begin{lemma}\label{lem:4-1}
		Let $\displaystyle \Psi=a+\sqrt2\sum_{k\geq1}b_k\cos(k\theta)$, where
		$a,b_k\in\R$ and $\displaystyle\sum_{k\geq1}w_kb_k^2<\infty$. Then we have
		\begin{align}\label{eqn:4-2}
			\norm{\Psi}_{L^3(\sigma)}^2\leq \norm{\Psi}_w^2
			:=a^2+\sum_{k\geq1}w_k b_k^2.
		\end{align}
	\end{lemma}
	
	\begin{proof}
		Since $w_k\geq1$, the series defining $\Psi$ converges in
		$L^2(\sigma)$. We shall estimate a signed cubic integral and
		pass to the absolute value by duality.
		
		\begin{enumerate}[(a)]
			\item Let $\Psi$ be an even trigonometric polynomial with real
			coefficients and mean $a\geq0$. Let's define
			\begin{align*}
				m=\sum_{k\geq1} b_k^2,\quad
				X=\sum_{k\geq1}(w_k-2)b_k^2,\quad T=\sum_{i,j\geq1}b_i b_j b_{i+j}.
			\end{align*}
			By the orthogonality of the cosine functions, for $i,j,k\geq1$ we have
			\begin{align*}
				4\int \cos(i\theta)\cos(j\theta)\cos(k\theta)\dd\sigma
				&=\ind_{\{i+j=k\}}+\ind_{\{i+k=j\}}+\ind_{\{j+k=i\}},\\
				\int \Psi^3\dd\sigma&=a^3+3am+\frac3{\sqrt2}T.
			\end{align*}
			To estimate $T$, let's define
			$\displaystyle U_k=\sum_{i=1}^{k-1} b_i^2b_{k-i}^2$ for $k\geq2$.
			Since $w_2-2=0$ and $w_1-2=2/7$, we write $b_1^2b_2=b_1(b_1b_2)$.
			In particular, we do not divide by $w_2-2$.
			The two applications of Cauchy--Schwarz are to the outer sum
			with weights $w_k-2$ and to the inner sum with $k-1$ terms.
			We obtain
			\begin{align*}
				T&=b_1(b_1b_2)+\sum_{k\geq3}b_k\sum_{i=1}^{k-1}b_i b_{k-i},\\
				|T|^2&\leq X\left[\frac72 b_1^2b_2^2+
				\sum_{k\geq3}\frac{(\sum_{i=1}^{k-1}b_i b_{k-i})^2}{w_k-2}\right]\\
				&\leq X\left[\frac72 b_1^2b_2^2+
				\sum_{k\geq3}\frac{k-1}{w_k-2}U_k\right].
			\end{align*}
			Since $(k-1)/(w_k-2)=6(k-1)/(7k-13)$ equals $3/2$ for $k=3$
			and is at most $6/5$ for $k\geq4$, we have
			\begin{align*}
				|T|^2\leq XB_0,\qquad
				B_0=\frac72 b_1^2b_2^2+\frac32U_3+\frac65\sum_{k\geq4}U_k.
			\end{align*}
			On the other hand,
			\begin{align*}
				m^2=\sum_{k\geq2}U_k,\qquad U_2=b_1^4,\qquad
				U_3=2b_1^2b_2^2,\qquad U_4=2b_1^2b_3^2+b_2^4 .
			\end{align*}
			Substitution yields
			\begin{align*}
				2m^2-B_0=2\left(b_1^2-\frac58 b_2^2\right)^2+\frac3{160}b_2^4
				+\frac85 b_1^2b_3^2+\frac45\sum_{k\geq5}U_k\geq0.
			\end{align*}
			It follows that $|T|^2\leq2Xm^2$. Let
			$Y=\norm{\Psi}_w=\sqrt{a^2+2m+X}$ and $t=a+\sqrt X$.
			Since $\displaystyle a=\int\Psi\dd\sigma\geq0$, we have
			\begin{align*}
				\int \Psi^3\dd\sigma
				&\leq a^3+3am+3m\sqrt X\\
				&=\tfrac12(3tY^2-t^3)-X^{3/2}
				=Y^3-\tfrac12(Y-t)^2(2Y+t)-X^{3/2}\leq Y^3.
			\end{align*}
			
			\item To pass from $\Psi^3$ to $|\Psi|^3$, we need a nonnegative
			kernel $K$ such that $\widehat K(\pm j)=1/w_j$ for $j\geq0$.
			Let's define $a_k=1/w_k$, $d_k=a_k-2a_{k+1}+a_{k+2}$ and
			\begin{align*}
				P_k=\left|\sum_{\ell=0}^k e^{i\ell\theta}\right|^2
				=\sum_{|j|\leq k}(k+1-|j|)e^{ij\theta},\qquad K=\sum_{k\geq0}d_kP_k.
			\end{align*}
			By \eqref{eqn:4-1}, we have
			\begin{align*}
				(d_0,d_1,d_2)&=\left(\frac58,-\frac{21}{80},\frac{11}{90}\right),\\
				d_k&=\frac{588}{(7k-1)(7k+6)(7k+13)}\quad\textnormal{for }k\geq3.
			\end{align*}
			Since $\displaystyle\sum_{k\geq0}|d_k|\norm{P_k}_1
			=\sum_{k\geq0}(k+1)|d_k|<\infty$, the series defining $K$ converges
			in $L^1(\sigma)$ and absolutely a.e. Hence we may change the order of summation.
			For each $j\geq0$, we obtain
			\begin{align*}
				\widehat K(\pm j)=\sum_{k\geq j}(k+1-j)d_k
				=\sum_{\ell\geq j}\sum_{k\geq\ell}d_k
				=\sum_{\ell\geq j}(a_\ell-a_{\ell+1})=a_j.
			\end{align*}
			It remains to show that $K\geq0$ a.e. Since $d_k>0$ for $k\geq3$
			and $P_k\geq0$, for $x=\cos\theta$ we have a.e.
			\begin{align*}
				K&\geq\frac58-\frac{21}{80}(2+2x)+\frac{11}{90}(1+2x)^2\\
				&=\frac{22}{45}x^2-\frac{13}{360}x+\frac29
				\geq\frac29-\frac{13}{360}>0.
			\end{align*}
			
			\item Let $\Psi$ be any real even trigonometric polynomial.
			Its mean may have either sign. Let's define
			\begin{align*}
				G=\Psi|\Psi|,\qquad H_0=K*|G|=K*\Psi^2 .
			\end{align*}
			Since $K\geq0$ and $\Psi^2$ is a trigonometric polynomial,
			$H_0$ is a nonnegative even trigonometric polynomial. In fact,
			\begin{align*}
				|K*G|\leq H_0,\qquad
				\widehat H_0(j)=\frac{\widehat{\Psi^2}(j)}{w_{|j|}}
				\qquad (j\in\mathbb Z).
			\end{align*}
			For every real even trigonometric polynomial $P$, we have
			$\norm{P}_w^2=\sum_{j\in\mathbb Z}w_{|j|}|\widehat P(j)|^2$,
			since $\sqrt2\cos(k\theta)=(e^{ik\theta}+e^{-ik\theta})/\sqrt2$.
			By (a) applied to $H_0$, we have $\norm{H_0}_3\leq\norm{H_0}_w$.
			Parseval's identity and H\"older's inequality yield
			\begin{align*}
				\norm{H_0}_w^2
				&=\sum_{j\in\mathbb Z}\frac{|\widehat{\Psi^2}(j)|^2}{w_{|j|}}
				=\langle\Psi^2,H_0\rangle
				\leq\norm{\Psi}_3^2\norm{H_0}_w.
			\end{align*}
			Hence $\norm{H_0}_w\leq\norm{\Psi}_3^2$. Since $G\in L^2(\sigma)$
			and $K\in L^1(\sigma)$, Young's inequality implies $K*G\in L^2(\sigma)$.
			By Cauchy--Schwarz and Parseval's identity, we obtain
			\begin{align*}
				\norm{\Psi}_3^6
				&=|\langle\Psi,G\rangle|^2
				\leq\norm{\Psi}_w^2\sum_{j\in\mathbb Z}
				\frac{|\widehat G(j)|^2}{w_{|j|}}
				=\norm{\Psi}_w^2\langle G,K*G\rangle\\
				&\leq\norm{\Psi}_w^2\langle\Psi^2,H_0\rangle
				=\norm{\Psi}_w^2\norm{H_0}_w^2
				\leq\norm{\Psi}_w^2\norm{\Psi}_3^4.
			\end{align*}
			This proves \eqref{eqn:4-2} for polynomials, including $\Psi=0$.
		\end{enumerate}
		
		For the series in the lemma, let $\Psi_N$ be its partial sum up to
		frequency $N$. Since $\Psi_N\to\Psi$ in $L^2(\sigma)$, a subsequence
		converges to $\Psi$ a.e. By Fatou's lemma along this subsequence,
		\begin{equation*}
			\norm{\Psi}_3^2\leq\liminf_{j\to\infty}\lVert\Psi_{N_j}\rVert_3^2
			\leq\lim_{j\to\infty}\left(a^2+\sum_{k=1}^{N_j}w_kb_k^2\right)
			=\norm{\Psi}_w^2.\qedhere
		\end{equation*}
	\end{proof}
	
	\section{Radial estimates for frequencies zero and two}\label{sec:5}
	
	We shall estimate the Fourier coefficients of a function in the disk.
	In this section we consider the constant term and the coefficient
	of $\cos(2\theta)$. In \textbf{Sections~\ref{sec:5} and~\ref{sec:6}},
	$b$ denotes a radial coefficient and $\dd\mu=r\dd r$ on $(0,1)$.
	For $b\in H^1_{\mathrm{loc}}((0,1])$ with $b(1)=0$, let's define
	\begin{align*}
		E_n(b)=\int_0^1\left(|b'|^2+\frac{n^2}{r^2}b^2\right)\dd\mu,\quad
		\mathcal L(b)=2\pi\int_0^1|b|^3\dd\mu,\quad
		Q_n(b)=\frac{2\pi E_n(b)}{\mathcal L(b)^{2/3}}.
	\end{align*}
	Throughout the proof we assume that $E_n(b)<\infty$ and take
	$b\ne0$ whenever we consider $Q_n(b)$. Since $b(1)=0$, by the
	Cauchy--Schwarz inequality we have
	\begin{align*}
		|b(r)|\leq \left(\int_r^1 t|b'(t)|^2\dd t\right)^{1/2}
		\left(\int_r^1\frac{\dd t}{t}\right)^{1/2}
		\leq E_n(b)^{1/2}\sqrt{\log(1/r)}.
	\end{align*}
	In particular, $b\in L^3(\mu)$. For $n=2k$ we shall prove that
	\begin{align}\label{eqn:5-1}
		Q_{2k}(b)\geq32.55\,w_k,\qquad
		\textnormal{with }\int_0^1 b^3\dd\mu=0\ \textnormal{required only for } k=0,1.
	\end{align}
	We treat $k=0,1$ here and $k\geq2$ in \textbf{Section~\ref{sec:6}}.
	We use a change of variable for which the cubic integral has
	constant weight. Let's define
	\begin{align*}
		d=\frac45,\qquad s=r^d,\qquad \psi(s)=\sqrt s\,b(r).
	\end{align*}
	Since $r\,\partial_r=d\,s\,\partial_s$, we obtain
	\begin{align*}
		r\dd r&=d^{-1}s^{2/d-1}\dd s=d^{-1}s^{3/2}\dd s,
		&rb'(r)&=d\sqrt s\left(\psi'-\frac{\psi}{2s}\right),\\
		|b|^3r\dd r&=d^{-1}|\psi|^3\dd s,
		&\frac{b^2}r\dd r&=d^{-1}\frac{\psi^2}{s^2}\dd s.
	\end{align*}
	Let $I=(a,b_*)\subset(0,1)$ and $I_r=(a^{1/d},b_*^{1/d})$.
	For $a>0$, integration by parts yields
	\begin{align*}
		\int_{I_r}|b'|^2r\dd r
		&=d\int_I\left(\psi'-\frac{\psi}{2s}\right)^2\dd s\\
		&=d\int_I\left(|\psi'|^2-\frac{\psi^2}{4s^2}\right)\dd s
		-d\left[\frac{\psi^2}{2s}\right]_{a}^{b_*}.
	\end{align*}
	If $n>0$, then
	\begin{align*}
		\int_0^1\frac{\psi^2}{s^2}\dd s
		&=d\int_0^1\frac{b^2}{r}\dd r\leq\frac d{n^2}E_n(b),\\
		\int_0^1|\psi'|^2\dd s
		&\leq2\int_0^1\left|\psi'-\frac{\psi}{2s}\right|^2\dd s
		+\frac12\int_0^1\frac{\psi^2}{s^2}\dd s
		\leq\left(\frac2d+\frac d{2n^2}\right)E_n(b).
	\end{align*}
	Hence $\psi\in H^1(0,1)$ and $\psi(0)=0$, since $\psi/s\in L^2(0,1)$.
	We can let $a\downarrow0$ in the integration by parts formula because
	\begin{align*}
		\frac{\psi(a)^2}{a}=\frac1a\left|\int_0^a\psi'(s)\dd s\right|^2
		\leq\int_0^a|\psi'|^2\dd s\longrightarrow0.
	\end{align*}
	When $n=0$, we use the formula only for $a>0$.
	Indeed, $b=1$ near the origin would imply $\psi(s)^2/s=1$ there.
	
	Suppose that $b=0$ outside $I_r$ and that $a>0$ or $n>0$.
	By local continuity and $b(1)=0$, $\psi$ has zero trace at the
	positive endpoints of $I$. Hence $\psi\in H^1_0(I)$, and we have
	\begin{align}\label{eqn:5-2}
		Q_n(b)=C\,\frac{\int_I (|\psi'|^2+\lambda_n\psi^2/s^2)\dd s}
		{(\int_I|\psi|^3\dd s)^{2/3}},\qquad
		\lambda_n=\frac{n^2}{d^2}-\frac14=\frac{25n^2-4}{16},
	\end{align}
	where $C=(2\pi)^{1/3}d^{5/3}$. To estimate $C$, we observe that
	\begin{align*}
		0<\frac{22}7-\pi
		=\int_0^1\frac{x^4(1-x)^4}{1+x^2}\dd x
		<\int_0^1x^4(1-x)^4\dd x=\frac1{630}.
	\end{align*}
	Indeed,
	\begin{align*}
		\frac{x^4(1-x)^4}{1+x^2}
		=x^6-4x^5+5x^4-4x^2+4-\frac4{1+x^2}.
	\end{align*}
	Since $3.14<\pi<22/7$, we have
	$1.27^3<C^3=2\pi(4/5)^5<1.28^3$.
	
	We need two inequalities for the numerator in \eqref{eqn:5-2}.
	Let $I=(\ell_0,r_*)$ be a bounded interval. For
	$0\ne\psi\in H^1_0(I)$, let's define
	\begin{align*}
		L=|I|,\quad D=\int_I|\psi'|^2,\quad N=\int_I\psi^2,\quad
		m=\int_I|\psi|^3.
	\end{align*}
	
	\begin{lemma}\label{lem:5-1}
		For any $a,b>0$, we have
		\begin{align}
			D&\geq8.6\,L^{-5/3}m^{2/3},\label{eqn:5-3}\\
			aD+bN&\geq(36/5)^{1/3}a^{1/6}b^{5/6}m^{2/3}.\label{eqn:5-4}
		\end{align}
	\end{lemma}
	
	\begin{proof}
		We use the sharp one-dimensional inequalities on an interval
		and on the real line. We record the normalizations and the rational
		bounds needed below.
		
		\begin{enumerate}[(a)]
			\item By Schmidt's Dirichlet inequality, as stated by
			Nazarov and Shcheglova~\cite[Theorem~1]{NS}, with exponents
			$2$ and $3$, we have
			\begin{align*}
				m^{1/3}&\leq K L^{5/6}D^{1/2},\qquad
				K=\frac{A(5/6)}{2A(1/2)A(1/3)},\qquad
				A(s)=\frac{\Gamma(1+s)}{s^s}.
			\end{align*}
			The substitution $t=z^3$ and the beta integral yield
			\begin{align*}
				I_0&:=\int_0^1\frac{\dd z}{\sqrt{1-z^3}}
				=\frac13\int_0^1t^{-2/3}(1-t)^{-1/2}\dd t
				=\frac{\Gamma(4/3)\Gamma(1/2)}{\Gamma(5/6)},\\
				K^{-1}&=\sqrt2\cdot3^{1/3}(6/5)^{1/6} I_0,\qquad
				D\geq 6(2/5)^{1/3}I_0^2L^{-5/3}m^{2/3}.
			\end{align*}
			To bound $I_0$ from below, we use $z=(1-t^2)/(1+t^2/2)$.
			Direct calculation yields
			\begin{align*}
				-\frac{\dd z}{\dd t}&=\frac{3t}{(1+t^2/2)^2},\\
				(1+t^2/2)^4(1-z^3)
				&=(1+t^2/2)\big((1+t^2/2)^3-(1-t^2)^3\big)\\
				&=\frac92t^2(1+t^6/8).
			\end{align*}
			Since $x\mapsto x^{-1/2}$ is convex, by Jensen's inequality
			we obtain
			\begin{align*}
				I_0=\sqrt2\int_0^1\frac{\dd t}{\sqrt{1+t^6/8}}
				\geq\sqrt2\left(1+\frac1{56}\right)^{-1/2}
				=\sqrt{\frac{112}{57}}.
			\end{align*}
			Since $0.73^3=0.389017<2/5$, we have
			\begin{align*}
				6(2/5)^{1/3} I_0^2>6\cdot0.73\cdot\frac{112}{57}
				=\frac{490.56}{57}>8.6 .
			\end{align*}
			This proves \eqref{eqn:5-3}.
			
			\item We extend $\psi$ by zero outside $I$. The sharp
			one-dimensional Gagliardo--Nirenberg inequality in
			\cite[(1.7), (1.9) and the paragraph following (1.9)]{DELL}
			applies on $H^1(\R)$ at exponent $3$. Under the change
			$V(s)=h(2s)$, the two integrals in that inequality become
			\begin{align*}
				\int_\R(|V'|^2+4V^2)\dd s&=2\int_\R(|h'|^2+h^2)\dd x,\qquad
				\int_\R |V|^3\dd s=\tfrac12\int_\R |h|^3\dd x .
			\end{align*}
			For every $h\in H^1(\R)$ we have
			\begin{align*}
				\int_{\R}(|h'|^2+h^2)\dd x
				\geq K_*\left(\int_{\R}|h|^3\dd x\right)^{2/3}
			\end{align*}
			with equality for $h_*(x)=(\cosh(x/2))^{-2}$.
			To compute $K_*$, we use $t=\tanh(x/2)$. We have
			\begin{align*}
				h_*'&=-t h_*,\qquad
				-h_*''+h_*=\tfrac32 h_*^2,\\
				\int_{\R}h_*^3\dd x&=2\int_{-1}^1(1-t^2)^2\dd t
				=4\left(1-\frac23+\frac15\right)=\frac{32}{15},\\
				K_*&=\frac{\int_{\R}h_*(-h_*''+h_*)\dd x}
				{(\int_{\R}h_*^3\dd x)^{2/3}}
				=\frac32(32/15)^{1/3}=(36/5)^{1/3}.
			\end{align*}
			For $\ell=\sqrt{a/b}$ and $h(x)=\psi(\ell x)$, we obtain
			\begin{align*}
				aD+bN&=\sqrt{ab}\,(\ell D+\ell^{-1}N)
				=\sqrt{ab}\int_{\R}(|h'|^2+h^2)\dd x\\
				&\geq\sqrt{ab}\,K_*(m/\ell)^{2/3}
				=(36/5)^{1/3}a^{1/6}b^{5/6}m^{2/3}.\qedhere
			\end{align*}
		\end{enumerate}
	\end{proof}
	
	We now use the condition on the signed cubic integral. For an
	open interval $J\subset(0,1)$, let's define
	\begin{align}\label{eqn:5-5}
		S_n(J)=\inf\{Q_n(b):b\ne0,\ E_n(b)<\infty,\ b(1)=0,\
		b=0\ \textnormal{a.e. outside }J\}.
	\end{align}
	The coefficient $b$ belongs to $H^1_{\mathrm{loc}}((0,1])$ as above.
	We impose no extra condition at $r=0$.
	
	\begin{lemma}\label{lem:5-2}
		If $b\ne0$ and $\displaystyle\int_0^1 b^3\dd\mu=0$, then
		\begin{align}\label{eqn:5-6}
			Q_n(b)\geq 2^{-2/3}\inf_{0<t<1}
			\big(S_n((0,t))+S_n((t,1))\big).
		\end{align}
	\end{lemma}
	
	\begin{proof}
		Since $b^3=(b^+)^3-(b^-)^3$ and $E_n(b)=E_n(b^+)+E_n(b^-)$,
		we have
		\begin{align*}
			\mathcal L(b^+)=\mathcal L(b^-)=\frac{\mathcal L(b)}2,\qquad
			Q_n(b)=2^{-2/3}\big(Q_n(b^+)+Q_n(b^-)\big).
		\end{align*}
		For $\sigma\in\{+,-\}$, let $J_j^\sigma$ be the components of
		$\{b^\sigma>0\}$. Let's define $v_j=b^\sigma\ind_{J_j^\sigma}$
		and $m_j=\mathcal L(v_j)$. Since $b^\sigma$ vanishes at each positive
		endpoint of $J_j^\sigma$ and $(b^\sigma)'=0$ a.e. on
		$\{b^\sigma=0\}$, we have
		\begin{align*}
			v_j'=\ind_{J_j^\sigma}(b^\sigma)'\quad\textnormal{a.e.},\qquad
			E_n(b^\sigma)=\sum_j E_n(v_j).
		\end{align*}
		For each sign $\sigma$, the numbers
		$\alpha_j=m_j/\mathcal L(b^\sigma)$ are positive and sum to one.
		Since $\alpha_j^{2/3}\geq\alpha_j$, we obtain
		\begin{align*}
			Q_n(b^\sigma)
			=\sum_j\alpha_j^{2/3}Q_n(v_j)
			\geq\sum_j\alpha_j Q_n(v_j).
		\end{align*}
		Hence at least one component satisfies $Q_n(v_j)\leq Q_n(b^\sigma)$.
		The two intervals chosen in this way for $+$ and $-$ are disjoint.
		Let $v_L$ and $v_R$ be the corresponding functions in order from
		left to right. For any $t$ separating the two intervals we have
		\begin{align*}
			2^{2/3}Q_n(b)
			&\geq Q_n(v_L)+Q_n(v_R)\geq S_n((0,t))+S_n((t,1))\\
			&\geq\inf_{0<\rho<1}\big(S_n((0,\rho))+S_n((\rho,1))\big).\qedhere
		\end{align*}
	\end{proof}
	
	To estimate $S_n((0,t))$, it suffices by scaling to consider $t=1$.
	For $n=0,2$, let's define $z_n(t)=b'(t)-nb(t)/t$. If $n=2$,
	then $b(t)^2=\psi(t^d)^2/t^d\to0$ as $t\downarrow0$ by the estimate
	before \eqref{eqn:5-2}. Since $b(1)=0$, in both cases we have
	\begin{align*}
		\int_\eps^1 z_n^2\dd\mu
		&=\int_\eps^1\left(|b'|^2+\frac{n^2}{t^2}b^2\right)t\dd t
		-n[b^2]_\eps^1\longrightarrow E_n(b).
	\end{align*}
	Integrating $(t^{-n}b(t))'=t^{-n}z_n(t)$ from $r$ to $1$, we obtain
	\begin{align*}
		b(r)&=-\int_0^1 K_n(r,t)z_n(t)\dd\mu(t),&
		K_n(r,t)&=\frac{\ind_{\{r<t\}}}{t}\left(\frac rt\right)^n.
	\end{align*}
	Let $r_<=\min\{r,\rho\}$ and $r_>=\max\{r,\rho\}$. The integral
	of the product of the two kernels is
	\begin{align*}
		G_n(r,\rho)&:=\int_0^1 K_n(r,t)K_n(\rho,t)\dd\mu(t)
		=(r\rho)^n\int_{r_>}^1 t^{-2n-1}\dd t,\\
		G_0(r,\rho)&=\log(1/r_>),\qquad
		G_2(r,\rho)=\frac{(r_</r_>)^2-(r\rho)^2}{4}.
	\end{align*}
	Let's define $J_n=\iint G_n^3\dd\mu(r)\dd\mu(\rho)$. By symmetry in
	$r$ and $\rho$ we have
	\begin{align*}
		J_0&=\int_0^1\rho^3\log^3(1/\rho)\dd\rho
		=\int_0^\infty e^{-4z}z^3\dd z=\frac{3!}{4^4}=\frac3{128},\\
		J_2&=\frac2{4^3}\int_0^1\frac{(1-\rho^4)^3}{\rho^6}
		\left(\int_0^\rho r^7\dd r\right)\rho\dd\rho
		=\frac1{256}\int_0^1\rho^3(1-\rho^4)^3\dd\rho=\frac1{4096}.
	\end{align*}
	For $M=\int_0^1|b|^3\dd\mu$ and
	$H_n(t)=\int_0^1 K_n(r,t)|b(r)|^2\dd\mu(r)$, Tonelli's theorem
	and H\"older's inequality yield
	\begin{align*}
		\int_0^1 H_n^2\dd\mu
		&=\iint G_n(r,\rho)|b(r)b(\rho)|^2\dd\mu(r)\dd\mu(\rho)\\
		&\leq J_n^{1/3}
		\left(\iint |b(r)b(\rho)|^3\dd\mu(r)\dd\mu(\rho)\right)^{2/3}
		=J_n^{1/3}M^{4/3}.
	\end{align*}
	Multiplying the bound for $|b(r)|$ by $|b(r)|^2$ and integrating,
	we obtain
	\begin{align*}
		M&\leq\iint K_n(r,t)|z_n(t)|\,|b(r)|^2\dd\mu(t)\dd\mu(r)\\
		&=\int_0^1 |z_n|H_n\dd\mu\leq E_n(b)^{1/2}J_n^{1/6}M^{2/3}.
	\end{align*}
	Hence for $M>0$ we have
	\begin{align*}
		M^{2/3}\leq E_n(b)J_n^{1/3},\qquad
		S_n((0,1))\geq(2\pi/J_n)^{1/3}.
	\end{align*}
	
	For $0<t<1$, let $A=t^{4/5}$ and $L=1-A$. After extending $b$ by zero
	for $r>1$, let's define $b_t(r)=b(r/t)$. By a change of variable,
	we have
	\begin{align*}
		E_n(b_t)=E_n(b),\qquad \mathcal L(b_t)=t^2\mathcal L(b),\qquad
		S_n((0,t))=t^{-4/3}S_n((0,1)).
	\end{align*}
	For the equality of infima, the inverse change of variable is
	$v\mapsto [r\mapsto v(tr)]$ for coefficients supported in $[0,t]$.
	Since $t^{-4/3}=A^{-5/3}$ and
	\begin{align*}
		6.44^3&=267.089984<256\cdot3.14/3<2\pi/J_0,\\
		29.5^3&=25672.375<8192\cdot3.14<2\pi/J_2,
	\end{align*}
	we obtain
	\begin{align}\label{eqn:5-7}
		S_0((0,t))\geq6.44 A^{-5/3},\qquad S_2((0,t))\geq29.5 A^{-5/3}.
	\end{align}
	
	We can now prove \eqref{eqn:5-1} for $k=0,1$.
	
	\begin{proposition}\label{prop:5-1}
		If $n\in\{0,2\}$, $b\ne0$ and $\displaystyle\int_0^1 b^3\dd\mu=0$, then
		\eqref{eqn:5-1} holds.
	\end{proposition}
	
	\begin{proof}
		By \textbf{Lemma~\ref{lem:5-2}}, it suffices to estimate
		$B_n(t)=S_n((0,t))+S_n((t,1))$ for $0<t<1$.
		For $a,b,A,L>0$ with $A+L=1$, by H\"older's inequality we have
		\begin{align*}
			a^{3/8}+b^{3/8}
			=(aA^{-5/3})^{3/8}A^{5/8}+(bL^{-5/3})^{3/8}L^{5/8}
			\leq(aA^{-5/3}+bL^{-5/3})^{3/8}.
		\end{align*}
		By raising both sides to the power $8/3$, we obtain
		\begin{align}\label{eqn:5-8}
			aA^{-5/3}+bL^{-5/3}\geq(a^{3/8}+b^{3/8})^{8/3}.
		\end{align}
		For $S_n((t,1))$, the interval in \eqref{eqn:5-2} is $I=(A,1)$.
		Since $Q_n$ is homogeneous of degree zero, we may assume
		$m=\int_A^1|\psi|^3\dd s=1$.
		
		\begin{enumerate}[(a)]
			\item If $n=0$, then $\lambda_0=-1/4$. By H\"older's
			inequality, \eqref{eqn:5-2} and \eqref{eqn:5-3}, we have
			\begin{align*}
				\int_A^1\frac{\psi^2}{s^2}\dd s
				&\leq\left(\frac{A^{-5}-1}{5}\right)^{1/3}
				\leq5^{-1/3}A^{-5/3},\\
				S_0((t,1))&\geq8.6C L^{-5/3}-\frac{C}{4\cdot5^{1/3}}A^{-5/3}
				\geq10.9L^{-5/3}-0.19A^{-5/3}.
			\end{align*}
			Here we have used $8.6\cdot1.27>10.9$ and $1.28/(4\cdot1.7)<0.19$.
			To apply \eqref{eqn:5-8} in both cases, we observe that
			\begin{align*}
				1.98^4&<3.93^2<6.25^{3/2},&
				2.445^4&<5.98^2<35.8<10.9^{3/2},\\
				3.555^4&<12.64^2<160<29.5^{3/2},&
				4.42^8&>19.5^4>380^2>52^3.
			\end{align*}
			Since $6.44-0.19=6.25$ and $2^{2/3}<1.59$, it follows from
			\eqref{eqn:5-7} and \eqref{eqn:5-8} that
			\begin{align*}
				B_0(t)&\geq6.25 A^{-5/3}+10.9 L^{-5/3}\\
				&\geq(1.98+2.44)^{8/3}>52>32.55\cdot 2^{2/3}.
			\end{align*}
			
			\item If $n=2$, then $\lambda_2=6$. Since the potential term
			is nonnegative, by \eqref{eqn:5-2} and \eqref{eqn:5-3} we have
			\begin{align*}
				S_2((t,1))&\geq 8.6C L^{-5/3}\geq 10.9 L^{-5/3},\\
				B_2(t)&\geq 29.5 A^{-5/3}+10.9 L^{-5/3}
				\geq(3.555+2.445)^{8/3}=6^{8/3}.
			\end{align*}
			The last line follows from \eqref{eqn:5-7} and \eqref{eqn:5-8}.
		\end{enumerate}
		By \eqref{eqn:5-6}, since $2.07^3<9$, we conclude that
		\begin{align*}
			Q_0(b)&\geq 2^{-2/3}\cdot52>32.55\,w_0,\\
			Q_2(b)&\geq 2^{-2/3}6^{8/3}=36\sqrt[3]9
			>36\cdot2.07>74.4=32.55\,w_1.\qedhere
		\end{align*}
	\end{proof}
	
	\section{Higher frequencies and the proof of \texorpdfstring{\textnormal{\textbf{Theorem~\ref{thm:1-2}}}}{Theorem 1.2}}\label{sec:6}
	
	For $n=2k\geq4$ we shall use part of the derivative term in
	\eqref{eqn:5-2} to improve the lower bound for the potential term.
	We use the remaining part in \eqref{eqn:5-4}.
	
	\begin{proposition}\label{prop:6-1}
		If $n=2k\geq4$, $b\ne0$, $b(1)=0$ and $E_n(b)<\infty$,
		then \eqref{eqn:5-1} holds.
	\end{proposition}
	
	\begin{proof}
		In \eqref{eqn:5-2}, let $I=(0,1)$ and $\psi(s)=\sqrt{s}\,b(s^{1/d})$.
		We write $D=\int_I|\psi'|^2$, $N=\int_I\psi^2$ and $m=\int_I|\psi|^3$.
		Let's define
		\begin{align*}
			\eta=\frac58,\qquad \xi=\sqrt{\frac14+\frac{\lambda_n}{\eta}}
			=\sqrt{10k^2-\frac3{20}}.
		\end{align*}
		For $0<s<1$, let's define
		\begin{align*}
			h(s)=s^{\xi+1/2}e^{-\xi s^2/2},\qquad v(s)=(1-s^2)h(s)>0.
		\end{align*}
		By differentiation, we have
		\begin{align*}
			\frac{h'}h&=\frac{\xi+1/2}s-\xi s,\qquad
			\frac{h''}h=\frac{\xi^2-1/4}{s^2}-2\xi(\xi+1)+\xi^2s^2,\\
			v''&=(1-s^2)h''-4sh'-2h .
		\end{align*}
		Since $\lambda_n/\eta=\xi^2-1/4$, we obtain
		\begin{align}
			-\frac{v''}v+\frac{\lambda_n}{\eta s^2}
			&=2\xi(\xi+1)-\xi^2s^2+\frac{4\xi+4-4\xi s^2}{1-s^2}\notag\\
			&=\xi^2+6\xi+\xi^2(1-s^2)+\frac4{1-s^2}\notag\\
			&=\xi^2+10\xi+\left(\xi\sqrt{1-s^2}-\frac2{\sqrt{1-s^2}}\right)^2.
			\label{eqn:6-1}
		\end{align}
		For $k\geq2$ we have $\xi\geq3.15k$, since
		$(10-3.15^2)k^2\geq0.31>3/20$. Hence
		\begin{align*}
			\eta(\xi^2+10\xi)&\geq\frac58(10k^2-3/20+31.5k)
			=B(k)+\frac{2k-3}{32}>B(k),\\
			B(k)&:=\frac{50k^2+157k}{8}.
		\end{align*}
		
		For $\psi\in C_c^\infty(I)$, integration by parts yields
		\begin{align*}
			\int_I v^2\left|\left(\frac\psi v\right)'\right|^2
			&=\int_I\left(|\psi'|^2-\frac{v'}v(\psi^2)'
			+\frac{(v')^2}{v^2}\psi^2\right)
			= D+\int_I \frac{v''}v\psi^2.
		\end{align*}
		By \eqref{eqn:6-1}, we obtain
		\begin{align}\label{eqn:6-2}
			\eta D+\lambda_n\int_I\frac{\psi^2}{s^2}\dd s
			\geq\eta\int_I\left(-\frac{v''}v+\frac{\lambda_n}{\eta s^2}\right)\psi^2
			\geq B(k)N.
		\end{align}
		For our $\psi\in H^1_0(I)$ choose $\psi_j\in C_c^\infty(I)$
		converging to $\psi$ in $H^1(I)$. By the one-dimensional Hardy
		inequality,
		\begin{align*}
			\int_I\frac{|\psi_j-\psi|^2}{s^2}\dd s
			\leq4\int_I|\psi_j'-\psi'|^2\dd s\longrightarrow0.
		\end{align*}
		Hence the leftmost and rightmost terms of \eqref{eqn:6-2}
		satisfy the same inequality for $\psi$.
		
		Since $1-\eta=3/8$, by \eqref{eqn:5-2} and \eqref{eqn:5-4} we have
		\begin{align}\label{eqn:6-3}
			Q_{2k}(b)&\geq C\frac{(3/8)D+B(k)N}{m^{2/3}}\notag\\
			&\geq C(36/5)^{1/3}(3/8)^{1/6}B(k)^{5/6}>2.08 B(k)^{5/6}.
		\end{align}
		Indeed, since $C^3=2\pi(4/5)^5>2.05$ and $0.61^2<3/8$, we have
		\begin{align*}
			C^3\frac{36}5\sqrt{3/8}>2.05\cdot7.2\cdot0.61=9.0036>9>2.08^3 .
		\end{align*}
		Since $B(2)=514/8>2^6$ and $B(3)=921/8=115.125$, we have
		\begin{align*}
			2.08B(2)^{5/6}&>2.08\cdot32=66.56>65.10=32.55\,w_2 .
		\end{align*}
		For $k=3$, we use
		\begin{align*}
			B(3)&<10.73^2<2.206^6,\qquad
			2.08B(3)=239.46>239.351=108.5\cdot2.206,\\
			2.08B(3)^{5/6}&=\frac{2.08B(3)}{B(3)^{1/6}}>108.5=32.55\,w_3 .
		\end{align*}
		For real $k\geq3$, differentiation yields
		\begin{align*}
			\frac{\dd}{\dd k}\log\frac{B(k)^{5/6}}{7k-1}
			&=\frac{5(100k+157)}{6(50k^2+157k)}-\frac7{7k-1}\\
			&=\frac{1400k^2-1599k-785}{6(50k^2+157k)(7k-1)}>0 .
		\end{align*}
		Hence for every integer $k\geq3$,
		\begin{equation*}
			\frac{Q_{2k}(b)}{w_k}
			>\frac{2.08 B(k)^{5/6}}{w_k}
			\geq\frac{2.08 B(3)^{5/6}}{w_3}>32.55 .\qedhere
		\end{equation*}
	\end{proof}
	
	\begin{proof}[Proof of \textbf{Theorem~\ref{thm:1-2}}]
		Let $\dd\sigma=\dd\theta/(2\pi)$, $\dd\nu=2\pi\dd\mu$,
		$e_0=1$ and $e_k(\theta)=\sqrt2\cos(2k\theta)$ for $k\geq1$.
		Since each $h\in V$ is even in both variables, we have
		$h(r,-\theta)=h(r,\theta)=h(r,\theta+\pi)$. Hence the Fourier
		series of $h$ has the form
		\begin{align*}
			h=\sum_{k\geq0} b_k e_k,\qquad
			b_k(r)=\int_0^{2\pi} h(r,\theta)e_k(\theta)\dd\sigma,\qquad b_k(1)=0.
		\end{align*}
		We justify the derivative and the trace of $b_k$. Choose
		$h_j\in C_c^\infty(B)$ converging to $h$ in $H^1(B)$.
		By averaging over the four changes of sign of the coordinates
		we can take $h_j$ even in $x$ and $y$. Let $b_{k,j}$ be its
		coefficient. For $0<\delta<1$, angular Cauchy--Schwarz yields
		\begin{align*}
			\int_\delta^1 (|b_{k,j}-b_{k,l}|^2+|b'_{k,j}-b'_{k,l}|^2)\dd r
			&\leq\frac{\norm{h_j-h_l}_{H^1(B)}^2}{2\pi\delta}.
		\end{align*}
		Hence $b_{k,j}\longrightarrow b_k$ in $H^1(\delta,1)$ and
		$b_k(1)=\lim_j b_{k,j}(1)=0$. Differentiation in $r$ and
		integration by parts in $\theta$ for $h_j$, followed by
		passage to the limit in $L^2(\delta,1)$, yield
		\begin{align*}
			b_k'(r)&=\int_0^{2\pi} h_r(r,\theta)e_k(\theta)\dd\sigma,\\
			\int_0^{2\pi} h_\theta(r,\theta)\sqrt2\sin(2k\theta)\dd\sigma
			&=-2k b_k(r)\qquad\textnormal{for }k\geq1 .
		\end{align*}
		We apply Parseval's identity to $h_r$ and $h_\theta$ on the
		annulus. As $\delta\downarrow0$, the monotone convergence theorem
		yields
		\begin{align}\label{eqn:6-4}
			\int_B|\nabla h|^2
			=\sum_{k\geq0}\int_0^1
			\left(|b_k'|^2+\frac{4k^2}{r^2}b_k^2\right)\dd\nu
			=2\pi\sum_{k\geq0}E_{2k}(b_k).
		\end{align}
		
		In order to apply \textbf{Proposition~\ref{prop:5-1}}, we need to find
		$h\ne0$ in $V$ for which the integrals of $b_0^3$ and $b_1^3$
		both vanish. On $S(V)=\{h\in V:\norm{\nabla h}_2=1\}\simeq S^2$,
		let's define
		\begin{align*}
			\Phi(h)=\left(\int_0^1 b_0^3\dd\mu,\ \int_0^1 b_1^3\dd\mu\right).
		\end{align*}
		We have $\Phi(-h)=-\Phi(h)$. The continuity of $\Phi$ follows
		from the linearity of $h\mapsto b_k$ and the inequalities
		\begin{align*}
			|b_k|^3\leq\left(\int |h|^2\dd\sigma\right)^{3/2}
			\leq\int |h|^3\dd\sigma,\qquad
			\norm{b_k}_{L^3(\nu)}\leq\norm{h}_{L^3(B)}\leq C_B\norm{\nabla h}_2.
		\end{align*}
		More explicitly, for $a,b\in L^3(\mu)$,
		\begin{align*}
			\left|\int_0^1(a^3-b^3)\dd\mu\right|
			\leq\norm{a-b}_{L^3(\mu)}
			\left(\norm{a}_{L^3(\mu)}^2+\norm{a}_{L^3(\mu)}\norm{b}_{L^3(\mu)}
			+\norm{b}_{L^3(\mu)}^2\right).
		\end{align*}
		Since $\dim V=3$, the Borsuk--Ulam theorem~\cite{Borsuk}
		applied to $\Phi:S(V)\longrightarrow\R^2$ yields an $h\in S(V)$
		such that $\Phi(h)=\Phi(-h)=-\Phi(h)$. Hence $\Phi(h)=0$.
		
		For such an $h$, by \textbf{Propositions~\ref{prop:5-1} and~\ref{prop:6-1}}
		we have
		\begin{align*}
			32.55\,w_k\norm{b_k}_{L^3(\nu)}^2\leq2\pi E_{2k}(b_k)
			\qquad\textnormal{for all }k\geq0.
		\end{align*}
		This includes $b_k=0$. By Minkowski's inequality for finite
		sums, monotone convergence and \eqref{eqn:6-4}, we obtain
		\begin{align*}
			\left\|\sum_{k\geq0}w_k b_k^2\right\|_{L^{3/2}(\nu)}
			&\leq\sum_{k\geq0}w_k\norm{b_k}_{L^3(\nu)}^2
			\leq\frac{2\pi}{32.55}\sum_{k\geq0} E_{2k}(b_k)
			=\frac1{32.55}\int_B|\nabla h|^2<\infty .
		\end{align*}
		In particular, $\sum_{k\geq0}w_k b_k(r)^2<\infty$ a.e.
		For a.e. $r$, the function $\Psi_r$ defined by
		\begin{align*}
			\Psi_r(t)=b_0(r)+\sqrt2\sum_{k\geq1} b_k(r)\cos(kt)
		\end{align*}
		therefore satisfies the hypotheses of \textbf{Lemma~\ref{lem:4-1}}.
		Since $h(r,\theta)=\Psi_r(2\theta)$ in $L^2(\sigma)$, periodicity yields
		\begin{align*}
			\left(\int_0^{2\pi}|h(r,\theta)|^3\dd\sigma\right)^{2/3}
			&=\left(\frac1{4\pi}\int_0^{4\pi}|\Psi_r(t)|^3\dd t\right)^{2/3}
			\leq\sum_{k\geq0} w_k b_k(r)^2.
		\end{align*}
		Taking the $L^{3/2}(\nu)$ norm of both sides, we conclude that
		\begin{align*}
			\norm{h}_{L^3(B)}^2
			&=\left\|\left(\int |h|^3\dd\sigma\right)^{2/3}\right\|_{L^{3/2}(\nu)}
			\leq\left\|\sum_{k\geq0}w_k b_k^2\right\|_{L^{3/2}(\nu)}
			\leq\frac1{32.55}\int_B|\nabla h|^2 .\qedhere
		\end{align*}
	\end{proof}
	
	\section{The number of nodal domains in the half-disk}\label{sec:7}
	
	Let $W=u+u\circ R$ and suppose that \eqref{eqn:3-1} holds.
	In this section we shall prove that $H\cap\{W>0\}$ and
	$H\cap\{W<0\}$ are connected.
	For $1<p<2$, we need the following estimate on $c=c_{\pi/2}$
	in order to apply \textbf{Theorem~\ref{thm:1-2}}.
	
	\begin{lemma}\label{lem:7-1}
		Let $1<p<2$ and $\kappa=q/(q-2)$. Then we have
		\begin{align}\label{eqn:7-1}
			\pi^{2/q-2/3}\norm{c}_\kappa<32.545<32.55.
		\end{align}
	\end{lemma}
	
	\begin{proof}
		Let's define $v_\xi=\xi u-(1-\xi)u\circ R$ for $0\leq\xi\leq1$.
		By \eqref{eqn:3-2}, $c=p\int_0^1|v_\xi|^{p-1}\dd\xi$.
		Since $\kappa>1$ and $(p-1)\kappa=q$, two applications of
		Jensen's inequality yield the pointwise estimate
		\begin{align*}
			\left(\frac cp\right)^\kappa
			&\leq\int_0^1|v_\xi|^q\dd\xi
			\leq\int_0^1\big(\xi |u|^q+(1-\xi)|u\circ R|^q\big)\dd\xi
			=\frac{|u|^q+|u\circ R|^q}{2}.
		\end{align*}
		Since $RB=B$ and $1/\kappa=1-2/q$, integration and \eqref{eqn:2-6}
		imply
		\begin{align*}
			\norm{c}_\kappa
			&\leq p(M_++M_-)^{1-2/q}
			\leq p(2M_H)^{1-2/q}=p\,2^{1-2/q}S_H .
		\end{align*}
		Let $\phi\in H^1_0(B)\setminus\{0\}$ be odd in $x$. The trace on
		$x=0$ is zero, since the traces from the two sides agree and
		are opposite. Hence $\phi|_H\in H^1_0(H)$. Since $|\nabla\phi|$
		and $|\phi|$ are even in $x$, both integrals over $H$ are half
		the corresponding integrals over $B$.
		By the definition of $S_H$, we obtain
		\begin{align*}
			S_H\leq\frac{\int_H|\nabla\phi|^2}{(\int_H|\phi|^q)^{2/q}}
			=2^{2/q-1}\frac{\int_B|\nabla\phi|^2}{\norm{\phi}_q^2}.
		\end{align*}
		Since $2^{1-2/q}\cdot2^{2/q-1}=1$, it follows that
		\begin{align}\label{eqn:7-2}
			\norm{c}_\kappa\leq p\,\frac{\int_B|\nabla\phi|^2}{\norm{\phi}_q^2}.
		\end{align}
		We shall estimate the right hand side of \eqref{eqn:7-2}
		with the same function $\phi$ for all $2<q<3$.
		For $z=r^2$, $a=3-2z$ and $b=4z(1-z)$, let's define
		\begin{align*}
			\phi&=x(1-x^2-y^2)
			\left(1-\frac23x^2-2y^2+\frac43 y^2(x^2+y^2)\right)\\
			&=\tfrac13r(1-z)\cos\theta\,(a-b\sin^2\theta).
		\end{align*}
		Since $0\leq z\leq1$, we have
		\begin{align*}
			0<\tfrac34+4(z-3/4)^2=a-b\leq a-b\sin^2\theta\leq a.
		\end{align*}
		Since $(1-z)(1-2z/3)\leq (1-5z/6)^2$, we obtain
		\begin{align*}
			|\phi|^2&\leq z(1-z)^2(1-2z/3)^2\leq z(1-5z/6)^4=:G(z),\\
			G'(z)&=(1-5z/6)^3(1-25z/6).
		\end{align*}
		Hence
		\begin{align}\label{eqn:7-3}
			\norm{\phi}_\infty^2\leq G(6/25)=\frac6{25}\left(\frac45\right)^4
			<0.32^2.
		\end{align}
		To compute $\displaystyle\int_B|\nabla\phi|^2$, we write
		$4\cos\theta\sin^2\theta=\cos\theta-\cos(3\theta)$.
		It follows that
		\begin{align*}
			\phi=U_1(r)\cos\theta+U_3(r)\cos(3\theta),\qquad U_n=r^n P_n(z),
		\end{align*}
		where
		\begin{align*}
			P_1(z)=1-2z+\tfrac43z^2-\tfrac13z^3,\qquad
			P_3(z)=\tfrac13(1-z)^2.
		\end{align*}
		Since $U_n'=nr^{n-1}P_n(r^2)+2r^{n+1}P_n'(r^2)$ and $P_n(1)=0$,
		for $n=1,3$ we have
		\begin{align*}
			I_n&:=\int_0^1\left(r|U_n'|^2+\frac{n^2}r U_n^2\right)\dd r\\
			&=\big[nr^{2n}P_n(r^2)^2\big]_0^1
			+4\int_0^1r^{2n+3}P_n'(r^2)^2\dd r
			=2\int_0^1 z^{n+1}P_n'(z)^2\dd z.
		\end{align*}
		By substituting $P_1'(z)=-2+8z/3-z^2$ and $P_3'(z)=-2(1-z)/3$,
		we obtain
		\begin{align*}
			I_1&=2\int_0^1 z^2(-2+8z/3-z^2)^2\dd z
			=2\left(\frac43-\frac83+\frac{20}9-\frac89+\frac17\right)=\frac27,\\
			I_3&=\frac89\int_0^1z^4(1-z)^2\dd z
			=\frac89\left(\frac15-\frac13+\frac17\right)=\frac8{945}.
		\end{align*}
		For $n,m\in\{1,3\}$ we have
		\begin{align*}
			\int_0^{2\pi}\cos(n\theta)\cos(m\theta)\dd\theta
			=\int_0^{2\pi}\sin(n\theta)\sin(m\theta)\dd\theta
			=\pi\ind_{\{n=m\}}.
		\end{align*}
		Integrating $r\phi_r^2+r^{-1}\phi_\theta^2$ over $r$ and $\theta$ yields
		\begin{align}\label{eqn:7-4}
			E:=\int_B|\nabla\phi|^2=\pi(I_1+I_3)=\frac{278\pi}{945}.
		\end{align}
		It remains to estimate $\norm{\phi}_q$ from below.
		For this purpose we compute $\displaystyle\int_B|\phi|^3$.
		If $j=0,1,2,3$, then by the change of variable $t=\sin\theta$
		we have
		\begin{align*}
			\int_0^{\pi/2}\cos^3\theta\sin^{2j}\theta\dd\theta
			=\int_0^1(1-t^2)t^{2j}\dd t=\frac2{(2j+1)(2j+3)}.
		\end{align*}
		Since $|\phi|$ is even in both $x$ and $y$, we need only integrate
		over the first quadrant. There $a-b\sin^2\theta>0$, so we can
		expand its cube without absolute values. Since
		$r^4\dd r=z^{3/2}\dd z/2$, we obtain
		\begin{align*}
			A:=\int_B|\phi|^3
			&=\frac2{27}\int_0^1 z^{3/2}(1-z)^3
			\sum_{j=0}^3\binom3j a^{3-j}(-b)^j
			\frac{2}{(2j+1)(2j+3)}\dd z\\
			&=\frac4{27}\int_0^1 z^{3/2}(1-z)^3
			\left(\frac{a^3}3-\frac{a^2b}5+\frac{3ab^2}{35}-\frac{b^3}{63}\right)\dd z.
		\end{align*}
		To avoid subtracting large terms, we use $s=1-z$. Since
		$a=1+2s$ and $b=4s(1-s)$, we have
		\begin{align*}
			105a^3-63a^2b+27ab^2-5b^3&=\sum_{j=0}^6 d_js^j,\\
			(d_0,\ldots,d_6)&=(105,378,936,520,672,-96,320).
		\end{align*}
		By the beta integral, for $0\leq j\leq6$ we obtain
		\begin{align*}
			J_j&:=\int_0^1 (1-s)^{3/2}s^{j+3}\dd s
			=\frac{\Gamma(5/2)\Gamma(j+4)}{\Gamma(j+13/2)},\\
			J_0&=\frac{3!}{(5/2)(7/2)(9/2)(11/2)}=\frac{32}{1155},
			\qquad \frac{J_{j+1}}{J_j}=\frac{2j+8}{2j+13}\quad (j<6).
		\end{align*}
		We use the common denominator $D_*=3\cdot13\cdot17\cdot19\cdot23=289731$.
		For $K_j=D_* J_j/J_0$, the above recurrence yields
		\begin{align*}
			(K_0,\ldots,K_6)&=(289731,178296,118864,83904,61824,47104,36864),\\
			\sum_{j=0}^6 d_j K_j
			&=105\cdot289731+378\cdot178296+936\cdot118864\\
			&\quad+520\cdot83904+672\cdot61824-96\cdot47104+320\cdot36864\\
			&=301524651 .
		\end{align*}
		Since $8505=27\cdot315$, we obtain
		\begin{align*}
			A&=\frac{4J_0}{8505D_*}\sum_{j=0}^6d_j K_j,\qquad
			\frac{301524651}{289731}=\frac{100508217}{96577}>1040.66,\\
			8505\cdot1155\,A&>128\cdot1040.66=133204.48\\
			&>133203.609=8505\cdot1155\cdot0.01356 .
		\end{align*}
		Hence $A>0.01356$. We also have
		\begin{align*}
			0.05685^3&<0.23845^2\cdot0.05685^2
			=(0.0135558825)^2<A^2,\qquad A^{2/3}>0.05685 .
		\end{align*}
		
		For $2<q<3$, by \eqref{eqn:7-3} we have
		\begin{align*}
			A&=\int_B|\phi|^{3-q}|\phi|^q\leq0.32^{3-q}\norm{\phi}_q^q,\\
			\pi(0.32/2)^3&<(22/7)(0.16)^3<0.01356<A .
		\end{align*}
		Since $p=q-1$, it follows from \eqref{eqn:7-2} that
		\begin{align}\label{eqn:7-5}
			\pi^{2/q-2/3}\norm{c}_\kappa
			&\leq\frac{(q-1)E}{A^{2/3}}
			\left(\frac{0.32\,\pi^{1/3}}{A^{1/3}}\right)^{2(3-q)/q}\notag\\
			&\leq\frac E{A^{2/3}}(q-1)2^{2(3-q)/q}.
		\end{align}
		For $L(q)=q\log(q-1)$ on $[2,3]$, we have
		\begin{align*}
			L''(q)&=\frac{q-2}{(q-1)^2}\geq0,\qquad
			L(q)\leq(3-q)L(2)+(q-2)L(3)=3(q-2)\log2,\\
			(q-1)2^{2(3-q)/q}&\leq 2^{(3(q-2)+2(3-q))/q}=2.
		\end{align*}
		By \eqref{eqn:7-4}, $E<6116/6615<0.925$.
		Since $32.545\cdot0.05685=1.85018325$, by \eqref{eqn:7-5} we obtain
		\begin{equation*}
			\pi^{2/q-2/3}\norm{c}_\kappa\leq\frac{2E}{A^{2/3}}
			<\frac{1.85}{0.05685}<32.545.\qedhere
		\end{equation*}
	\end{proof}
	
	\Needspace{6\baselineskip}
	\begin{proposition}\label{prop:7-1}
		If \eqref{eqn:3-1} holds, then $\{W\ne0\}\cap H$ has exactly two
		components, one of each sign.
	\end{proposition}
	
	\begin{proof}
		By \textbf{Proposition~\ref{prop:3-1}}, $W$ changes sign in $H$.
		Since $W$ is continuous, each component of $\{W\ne0\}\cap H$
		has a fixed sign. There are at least two components, and if there
		are only two, each sign occurs on exactly one of them.
		Suppose that there are at least three components.
		Let $S(x,y)=(x,-y)$. By \textbf{Lemma~\ref{lem:3-3}}, there exists
		a subspace $V$ of $H^1_0(B)$ such that
		\begin{align*}
			\dim V=3,\qquad h\circ R=h\circ S=h,\qquad
			\int_B|\nabla h|^2=\int_B ch^2\qquad\textnormal{for all }h\in V.
		\end{align*}
		We consider the following two cases.
		
		\begin{enumerate}[(a)]
			\item For $1<p<2$, let $\kappa=q/(q-2)$ and choose $0\ne h\in V$ as in
			\textbf{Theorem~\ref{thm:1-2}}. Since $1/\kappa+2/q=1$ and $q<3$,
			H\"older's inequality yields
			\begin{align*}
				\int_B|h|^q&\leq
				\left(\int_B|h|^3\right)^{q/3}\pi^{1-q/3},
				&\norm{h}_q^2&\leq\pi^{2/q-2/3}\norm{h}_3^2.
			\end{align*}
			Applying H\"older's inequality to $ch^2$ and using
			\eqref{eqn:7-1}, we obtain
			\begin{align*}
				32.55\norm{h}_3^2
				&\leq \int_B|\nabla h|^2=\int_B ch^2
				\leq\norm{c}_\kappa\norm{h}_q^2\\
				&\leq \pi^{2/q-2/3}\norm{c}_\kappa\norm{h}_3^2
				<32.545\norm{h}_3^2<32.55\norm{h}_3^2.
			\end{align*}
			This is a contradiction.
			
			\item If $p\geq2$, then $f'(t)=p|t|^{p-1}$ is convex.
			By the definition of $c$, we have
			\begin{align*}
				c\leq\int_0^1\big((1-\xi)f'(-u\circ R)+\xi f'(u)\big)\dd\xi
				=\frac{f'(u\circ R)+f'(u)}2.
			\end{align*}
			For each $h\in V$, since $h\circ R=h$, we obtain
			\begin{align*}
				\int_B f'(u\circ R)h^2=\int_B f'(u)(h\circ R)^2=\int_B f'(u)h^2.
			\end{align*}
			It follows that
			\begin{align*}
				Q(h)=\int_B\big(|\nabla h|^2-f'(u)h^2\big)
				=\int_B\left(c-\frac{f'(u\circ R)+f'(u)}2\right)h^2\leq0.
			\end{align*}
			By \eqref{eqn:2-3}, $Z$ has codimension two in $H^1_0(B)$.
			It follows that
			\begin{align*}
				\dim(V\cap Z)\geq3-2=1.
			\end{align*}
			Let $0\ne h\in V\cap Z$. By the above estimate and
			\eqref{eqn:2-3}, we have
			\begin{align*}
				0\geq Q(h)\geq0,\qquad -\Delta h=f'(u)h\quad\textnormal{in } B.
			\end{align*}
			Since $h\circ R=h$, we also have
			\begin{align*}
				f'(u)h=-\Delta h=-\Delta(h\circ R)=f'(u\circ R)h.
			\end{align*}
			Both right hand sides belong to $L^2(B)$, so
			$(f'(u)-f'(u\circ R))h=0$ a.e. in $B$. For $X\in H$,
			\eqref{eqn:2-9} implies $u(X)>u(RX)$. In particular,
			\begin{align*}
				W(X)\ne0
				&\quad\Longrightarrow\quad
				u(X)^2-u(RX)^2=(u(X)-u(RX))W(X)\ne0\\
				&\quad\Longrightarrow\quad f'(u(X))\ne f'(u(RX)).
			\end{align*}
			Hence $h=0$ a.e. on $H\cap\{W\ne0\}$. By
			\textbf{Lemma~\ref{lem:3-3}}, $h=0$ a.e. on $\{W=0\}$ as well.
			Since $h\circ R=h$, we have $h=0$ in $H^1_0(B)$,
			contrary to the choice of $h$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\section{Signs on the boundary of the half-disk}\label{sec:8}
	
	In this section we use \textbf{Proposition~\ref{prop:7-1}} to compare
	the integrals of $g^2$ over the two semicircles. Throughout
	this section and \textbf{Section~\ref{sec:9}}, we assume \eqref{eqn:3-1}.
	
	Let's define $\Gamma_\pm=\partial B\cap\{\pm x>0\}$ and
	$I_0=\{(0,y):|y|<1\}$. Let $\nu_{\mathrm{in}}$ be the inward unit
	normal to $\partial H$. Since $W_x(0,y)=0$ and $W=0$ on $\Gamma_+$,
	by Taylor's formula we have, as $\delta\downarrow0$,
	\begin{align}\label{eqn:8-1}
		W(P+\delta\nu_{\mathrm{in}})=
		\begin{cases}
			2u(0,y)+O(\delta^2), & P=(0,y)\in I_0,\\
			\delta b(\theta)+O(\delta^2), & P=(\cos\theta,\sin\theta)\in\Gamma_+.
		\end{cases}
	\end{align}
	In view of \eqref{eqn:8-1}, the function $\mathcal B$ on
	$I_0\cup\Gamma_+$ is defined by
	\begin{align*}
		\mathcal B(P)=
		\begin{cases}
			2u(0,y) &\textnormal{if } P=(0,y)\in I_0,\\
			b(\theta) &\textnormal{if } P=(\cos\theta,\sin\theta)\in\Gamma_+.
		\end{cases}
	\end{align*}
	
	We shall use the following consequence of the crossing lemma of
	Pascoletti and Zanolin~\cite[Lemma~7]{PZ}. Let $K$ be a closed
	half-disk or a closed circular sector of angle in $(0,\pi)$.
	If $P_1,P_2,P_3,P_4$ occur in this cyclic order on $\partial K$
	and $\gamma_{13},\gamma_{24}$ are continuous paths in $K$ joining
	the indicated points, then
	\begin{align}\label{eqn:8-2}
		\gamma_{13}([0,1])\cap\gamma_{24}([0,1])\ne\varnothing .
	\end{align}
	Indeed, $K$ is homeomorphic to a closed square. Choose one corner
	on each open boundary arc between consecutive points. The four
	points lie on four different sides, and the two compact connected
	images each join opposite sides. These are precisely the hypotheses
	of the crossing lemma.
	
	\begin{lemma}\label{lem:8-1}
		After replacing $u$ by $-u\circ R$ if necessary, we have
		\begin{align}
			b(0)&\leq0,\quad u(0,y)\geq0\ (|y|<1),\quad u>0\ \textnormal{in }H,
			\label{eqn:8-3}\\
			\int_{\Gamma_+}g^2\dd S&>\frac12\int_{\partial B}g^2\dd S.
			\label{eqn:8-4}
		\end{align}
	\end{lemma}
	
	\begin{proof}
		We claim that if $P_1,\ldots,P_4$ are four points of
		$I_0\cup\Gamma_+$ in cyclic order on $\partial H$, then
		\begin{align}\label{eqn:8-5}
			(\operatorname{sgn}\mathcal B(P_j))_{j=1}^4\ne(+,-,+,-).
		\end{align}
		If this were not true, then by \eqref{eqn:8-1} we could choose four
		disjoint inward normal segments at $P_1,\ldots,P_4$ on which
		$W$ has signs $+,-,+,-$ in $H$, respectively.
		By \textbf{Proposition~\ref{prop:7-1}}, we can join the two interior
		endpoints of each sign by a path in $H$ on which $W$ has
		that sign. Including the four normal segments, we obtain
		\begin{align*}
			\gamma_{13}(0)&=P_1,\quad \gamma_{13}(1)=P_3,\quad
			&\gamma_{13}((0,1))&\subset H\cap\{W>0\},\\
			\gamma_{24}(0)&=P_2,\quad \gamma_{24}(1)=P_4,\quad
			&\gamma_{24}((0,1))&\subset H\cap\{W<0\}.
		\end{align*}
		The four endpoints are distinct. By \eqref{eqn:8-2} with
		$K=\overline H$, the paths meet in $H$, which is impossible.
		This proves \eqref{eqn:8-5}.
		
		Let's define $I_\pm=\{\theta\in I:\pm b(\theta)>0\}$,
		where $I=(0,\pi/2)$. By \eqref{eqn:3-6}, both $I_+$ and $I_-$
		are nonempty. We claim that either $\sup I_-\leq\inf I_+$ or
		$\sup I_+\leq\inf I_-$. If neither inequality holds, we can
		choose $\alpha_1<\alpha_2$ and $\alpha_3<\alpha_4$ such that
		$\alpha_1,\alpha_4\in I_-$ and $\alpha_2,\alpha_3\in I_+$.
		Since $b$ is even, we have
		\begin{align*}
			-\alpha_2<-\alpha_1<\alpha_3<\alpha_4,\qquad
			b(-\alpha_2)>0,\quad b(-\alpha_1)<0,\quad
			b(\alpha_3)>0,\quad b(\alpha_4)<0 .
		\end{align*}
		The four corresponding points on $\Gamma_+$ contradict
		\eqref{eqn:8-5}.
		
		If $\sup I_+\leq\inf I_-$, we replace $u$ by
		$\widetilde u(X)=-u(RX)=-u(-X)$. This is a rotation by $\pi$
		followed by a change of sign, since $u$ is even in $y$. Hence
		$\widetilde u=T_{-1,-I_2}u\in\mathcal M$ by \eqref{eqn:2-1}.
		We have
		\begin{align*}
			\widetilde u_\theta(r,\theta)&=u_\theta(r,\pi-\theta),&
			\widetilde g(\theta)&=-g(\pi-\theta),&
			\widetilde g'(\theta)&=g'(\pi-\theta),\\
			\widetilde W_\beta(X)&=-W_\beta(-X),&
			\widetilde W&=-W,&\widetilde b&=-b.
		\end{align*}
		Hence \eqref{eqn:2-8}, \eqref{eqn:3-1} and the conclusion of
		\textbf{Proposition~\ref{prop:7-1}} still hold.
		We may therefore assume that $\sup I_-\leq\inf I_+$.
		Let $t_0=\sup I_-$. Since $0<t_0\leq\inf I_+<\pi/2$,
		by the continuity of $b$ we have
		\begin{align*}
			b\leq0\ \textnormal{on }[0,t_0],\qquad b\geq0\ \textnormal{on }[t_0,\pi/2].
		\end{align*}
		Since $g(\theta)>g(\pi-\theta)$ on $I$ by \eqref{eqn:2-8},
		the function $D(\theta)=(g(\theta)-g(\pi-\theta))b(\theta)$
		has the same sign as $b(\theta)$. In particular,
		$(\cos t_0-\cos\theta)D(\theta)\geq0$ on $I$, with strict
		inequality on $I_-\cup I_+$. By \eqref{eqn:3-5} we obtain
		\begin{align*}
			\frac12\left(\int_{\Gamma_+}g^2\dd S-\int_{\Gamma_-}g^2\dd S\right)
			&=\int_I D(\theta)\dd\theta\\
			&=\frac1{\cos t_0}\int_I(\cos t_0-\cos\theta)D(\theta)\dd\theta>0.
		\end{align*}
		This proves \eqref{eqn:8-4}.
		
		To prove \eqref{eqn:8-3}, let $\theta_\pm\in I_\pm$.
		Since $-\theta_+<\theta_-<\theta_+$, the signs of $b$ at these
		three angles are $+,-,+$, respectively. If $u(0,y)<0$ for some
		$|y|<1$, then these three points of $\Gamma_+$ and $(0,y)$
		contradict \eqref{eqn:8-5}. Hence $u(0,y)\geq0$ for $|y|<1$.
		By \eqref{eqn:2-8} and the symmetry in $y$, we have
		\begin{align*}
			u(r,\theta)-u(r,\pi/2)
			=-\int_{|\theta|}^{\pi/2}u_\varphi(r,\varphi)\dd\varphi>0
			\qquad\textnormal{for all }0<r<1,\quad |\theta|<\pi/2,
		\end{align*}
		which implies that $u>0$ in $H$. Since $b(0)\leq0$,
		the proof of \eqref{eqn:8-3} is complete.
	\end{proof}
	
	\section{Rotation of the reflecting line}\label{sec:9}
	
	In this section we shall prove that if $u$ is negative at
	a point on a ray of angle $\alpha\in(\pi/2,\pi)$, then $u$
	is nonpositive at every point farther out on the same ray.
	We choose $u$ as in \textbf{Lemma~\ref{lem:8-1}}.
	
	Fix $\alpha\in(\pi/2,\pi)$. Let $\mathcal P=(0,1)\times[0,\pi]$
	with the relative topology. For $\pi/2\leq\beta\leq\alpha$,
	let's define
	\begin{align*}
		E_\beta=\{(r,\theta)\in\mathcal P:u(r,\theta)<0,\ W_\beta(r,\theta)<0\}.
	\end{align*}
	We identify $(r,\theta)$ with $(r\cos\theta,r\sin\theta)$ and
	write $\dd X=r\dd r\dd\theta$. For $A\subset\mathcal P$, $|A|$
	always denotes $\int_A r\dd r\dd\theta$, the area in the disk.
	Since $\mathcal P$ is locally
	path connected and $E_\beta$ is open in $\mathcal P$, each
	component of $E_\beta$ is open in $\mathcal P$ and path connected.
	
	We claim that $E_{\beta_1}\subset E_{\beta_2}$ if
	$\pi/2\leq\beta_1\leq\beta_2\leq\alpha$. Indeed, we have
	\begin{align}\label{eqn:9-1}
		\cos\theta-\cos(2\beta-\theta)=-2\sin\beta\sin(\theta-\beta).
	\end{align}
	By \eqref{eqn:2-8}, \eqref{eqn:2-9} and \eqref{eqn:9-1},
	for each $0<r<1$ we obtain
	\begin{align*}
		0\leq\theta\leq\beta:\quad
		&W_\beta(r,\theta)\leq 2u(r,\theta),\\
		\beta\leq\theta\leq\pi:\quad
		&0\leq2\beta-\theta\leq\theta,\qquad
		\partial_\beta W_\beta(r,\theta)=2u_\theta(r,2\beta-\theta)\leq0.
	\end{align*}
	If $u(r,\theta)<0$, then $W_\beta(r,\theta)$ is nonincreasing
	in $\beta$ for $\beta\leq\theta$ and is negative for
	$\beta\geq\theta$. This proves the claim. Moreover, if
	$(r,\theta)\in E_\beta$ and $\theta\leq\beta$, then
	\begin{align}\label{eqn:9-2}
		W_\beta(r,\varphi)\leq2u(r,\varphi)\leq2u(r,\theta)<0
		\qquad\textnormal{for all }\theta\leq\varphi\leq\beta.
	\end{align}
	Let's define $P(x,y)=(x,|y|)$. By \eqref{eqn:8-3}, we have
	$u\geq0$ for $x\geq0$. If $x<0$, then $2u<W$ by
	\eqref{eqn:2-9}. Since $W\circ R=W$ and $W(x,-y)=W(x,y)$,
	by \textbf{Proposition~\ref{prop:7-1}} we obtain
	\begin{align}\label{eqn:9-3}
		E_{\pi/2}=P\big(R(H\cap\{W<0\})\big),\qquad N(E_{\pi/2})=1.
	\end{align}
	To prove that $E_\alpha$ is connected, we shall show that
	every component of $E_\alpha$ meets $E_{\pi/2}$.
	For this purpose we need the following estimate.
	
	\begin{lemma}\label{lem:9-1}
		Let $C$ be a component of $E_\alpha$. For each
		$\beta\in[\pi/2,\alpha]$, we have
		\begin{align}\label{eqn:9-4}
			E_\beta\cap C\ne\varnothing
			\quad\Longrightarrow\quad
			|E_\beta\cap C|\geq m_0:=\frac{\pi\lambda_1(B)}{4P_0}>0.
		\end{align}
		Here $\lambda_1(\Omega)$ is the first Dirichlet eigenvalue of
		$-\Delta$ in $\Omega$.
	\end{lemma}
	
	\begin{proof}
		Let $(r_0,\theta)\in E_\beta\cap C$ and
		$\theta_0=\max\{\theta,\beta\}$. By \eqref{eqn:9-2}, we have
		$\{r_0\}\times[\theta,\theta_0]\subset E_\beta$.
		This segment is connected, lies in $E_\alpha$ and meets $C$
		at $(r_0,\theta)$. Hence $X_0=(r_0,\theta_0)\in E_\beta\cap C$.
		
		Let $D$ be the component of $\{W_\beta<0\}$ in $B$ containing
		$X_0$. For $h=|W_\beta|\ind_D$, by the Faber--Krahn inequality~\cite{BDV} and
		\textbf{Lemma~\ref{lem:3-1}} we have
		\begin{align}\label{eqn:9-5}
			\frac{\pi\lambda_1(B)}{|D|}\leq\lambda_1(D)
			\leq\frac{\int_D|\nabla h|^2}{\int_D h^2}
			=\frac{\int_D c_\beta h^2}{\int_D h^2}\leq P_0.
		\end{align}
		It suffices to prove that $|D|\leq4|E_\beta\cap C|$.
		Let $n_\beta=(-\sin\beta,\cos\beta)$. The map $T_\beta$ is defined by
		\begin{align*}
			T_\beta X=X-2\min\{X\cdot n_\beta,0\}\,n_\beta
			=\begin{cases}
				X &\textnormal{if } X\cdot n_\beta\geq0,\\
				R_\beta X &\textnormal{if } X\cdot n_\beta<0.
			\end{cases}
		\end{align*}
		For $X\in D$, let $Y=T_\beta X=(r,\varphi)$ in polar coordinates.
		Since $W_\beta(0)=2u(0)\geq0$, we have $r>0$.
		Since $Y\cdot n_\beta\geq0$, we may choose $\varphi$ such that
		$\beta\leq\varphi\leq\beta+\pi$. By \eqref{eqn:9-1} and
		\eqref{eqn:2-9}, we obtain
		\begin{align*}
			\cos\varphi-\cos(2\beta-\varphi)&=-2\sin\beta\sin(\varphi-\beta)\leq0,\\
			u(Y)&=\min\{u(X),u(R_\beta X)\}\leq\tfrac12 W_\beta(X)<0,\\
			W_\beta(Y)&=W_\beta(X)<0.
		\end{align*}
		We claim that $PY\in E_\beta$. If $\varphi\leq\pi$, then $PY=Y$
		and the claim follows. If $\pi\leq\varphi\leq\beta+\pi$,
		then $\sin(2\beta)\leq0$ and $\sin\varphi\leq0$. Hence
		\begin{align*}
			\cos(2\beta-\varphi)-\cos(2\beta+\varphi)
			&=2\sin(2\beta)\sin\varphi\geq0,\\
			W_\beta(PY)-W_\beta(Y)
			&=u(r,2\beta+\varphi)-u(r,2\beta-\varphi)\leq0.
		\end{align*}
		Since $u(PY)=u(Y)<0$, this proves the claim.
		
		Since $P$ and $T_\beta$ are continuous, $P(T_\beta D)$ is
		connected and lies in $E_\beta\subset E_\alpha$. Moreover,
		$\beta\leq\theta_0\leq\pi$ implies
		\begin{align*}
			X_0\cdot n_\beta=r_0\sin(\theta_0-\beta)\geq0,\qquad
			P(T_\beta X_0)=P X_0=X_0\in C .
		\end{align*}
		Hence $P(T_\beta D)\subset A:=E_\beta\cap C$.
		Let $S(x,y)=(x,-y)$. For $X\in D$, we have
		\begin{align*}
			T_\beta X\in A\cup SA,\qquad
			X\in\{T_\beta X,R_\beta T_\beta X\}.
		\end{align*}
		Since $A$ is relatively open in $\mathcal P$ and reflections preserve
		area, by \eqref{eqn:9-5} we obtain
		\begin{align*}
			D\subset A\cup SA\cup R_\beta A\cup R_\beta SA,\qquad
			4m_0\leq |D|\leq4|A|=4|E_\beta\cap C|.
		\end{align*}
		This completes the proof of \eqref{eqn:9-4}.
	\end{proof}
	
	\Needspace{6\baselineskip}
	\begin{lemma}\label{lem:9-2}
		$E_\alpha$ is connected.
	\end{lemma}
	
	\begin{proof}
		Let $C$ be any component of $E_\alpha$. Let's define
		\begin{align*}
			J_C=\{\beta\in[\pi/2,\alpha]:E_\beta\cap C\ne\varnothing\}
			=\bigcup_{X\in C}\{\beta\in[\pi/2,\alpha]:W_\beta(X)<0\},
		\end{align*}
		where the last equality follows from $u<0$ in $C$.
		Since $W_\beta(X)$ is continuous in $\beta$ for each $X\in C$,
		$J_C$ is open in $[\pi/2,\alpha]$.
		
		We claim that $J_C$ is also closed in $[\pi/2,\alpha]$.
		If this were not true, there would exist $\beta_j\in J_C$ such
		that $\beta_j\longrightarrow\tau\in[\pi/2,\alpha]\setminus J_C$. In this case
		we have
		\begin{align*}
			W_\tau\geq0\ \textnormal{on } C,\qquad
			-\Delta W_\tau=c_\tau W_\tau\geq0\ \textnormal{in }C^\circ,
			\qquad C^\circ=C\cap\{y>0\}.
		\end{align*}
		If $W_\tau$ vanishes at an interior point of $C^\circ$, then by
		the strong maximum principle it vanishes in a ball about that
		point. By unique continuation~\cite{Ar}, we have $W_\tau\equiv0$
		in $B$, contrary to \eqref{eqn:3-1}. Hence $W_\tau>0$ in $C^\circ$.
		Since $|C\setminus C^\circ|=0$, the functions
		$\ind_{\{W_{\beta_j}<0\}}$ converge to zero a.e. in $C$.
		By \textbf{Lemma~\ref{lem:9-1}} and the dominated convergence theorem,
		we obtain
		\begin{align*}
			0<m_0\leq |E_{\beta_j}\cap C|
			=\int_C\ind_{\{W_{\beta_j}<0\}}\dd X\longrightarrow0.
		\end{align*}
		This contradiction proves the claim. Since $\alpha\in J_C$,
		we have $J_C=[\pi/2,\alpha]$. In particular, $C\cap E_{\pi/2}$
		is nonempty. By \eqref{eqn:9-3}, $E_{\pi/2}$ is connected and
		therefore lies in a single component of $E_\alpha$. Since $C$
		was arbitrary, $E_\alpha$ is connected.
	\end{proof}
	
	\begin{proposition}\label{prop:9-1}
		If $\pi/2<\alpha<\pi$ and $0<r_1<r_2<1$, then
		\begin{align*}
			u(r_1,\alpha)<0\quad\Longrightarrow\quad u(r_2,\alpha)\leq0.
		\end{align*}
	\end{proposition}
	
	\begin{proof}
		Suppose on the contrary that $u(r_1,\alpha)<0<u(r_2,\alpha)$.
		By \eqref{eqn:2-8}
		and \eqref{eqn:8-3}, we have
		\begin{align*}
			W_\alpha(r_1,\alpha)&=2u(r_1,\alpha)<0<2u(r_2,\alpha)=W_\alpha(r_2,\alpha),\\
			\lim_{r\uparrow1}\frac{W_\alpha(r,\pi)}{1-r}
			&=g(\pi)+g(2\alpha-\pi)<g(\pi)+g(0)=b(0)\leq0.
		\end{align*}
		Since the above limit is negative, we may choose $R_*\in(r_2,1)$
		such that
		\begin{align*}
			2u(r,\pi)\leq W_\alpha(r,\pi)=W_\alpha(r,2\alpha-\pi)<0
			\qquad\textnormal{for all }R_*\leq r<1.
		\end{align*}
		In particular, $(r_1,\alpha)$ and $(R_*,\pi)$ belong to
		$E_\alpha$. By \textbf{Lemma~\ref{lem:9-2}}, a continuous path
		$(r(t),\theta(t))$, $0\leq t\leq1$, in $E_\alpha$ joins these
		two points. By \eqref{eqn:9-2}, we may replace $\theta(t)$ by
		$\max\{\theta(t),\alpha\}$ and assume that
		$\alpha\leq\theta(t)\leq\pi$.
		
		Write $e_\theta=(\cos\theta,\sin\theta)$ and consider the closed sector
		\begin{align*}
			K=\{r e_\theta:0\leq r\leq1,\ \alpha\leq\theta\leq\pi\}.
		\end{align*}
		The path just constructed lies in $K$. We denote it by $\gamma_{13}$.
		It joins $P_1=r_1e_\alpha$ to $P_3=R_*e_\pi$ and $W_\alpha<0$ on it.
		
		Let $P_2=r_2 e_\alpha$ and let $D_+$ be the nodal domain of
		$W_\alpha$ in $B$ containing $P_2$. Since $P_1,P_2\in\sect_\alpha$
		and $W_\alpha(P_1)<0<W_\alpha(P_2)$, by
		\textbf{Lemma~\ref{lem:3-2}} we have $D_+\not\subset\sect_\alpha$.
		Choose a path $\zeta:[0,1]\to D_+$ from $P_2$ to a point outside
		$\sect_\alpha$. Let
		\begin{align*}
			t_0=\min\{t\in[0,1]:\zeta(t)\notin\sect_\alpha\}.
		\end{align*}
		Since $\sect_\alpha$ is open, $t_0>0$ and
		$\zeta(t_0)\in\partial\sect_\alpha\cap B$. Hence for some $0\leq\rho<1$,
		\begin{align*}
			\zeta(t_0)\in\{\rho e_{2\alpha-\pi},\rho e_\pi\}.
		\end{align*}
		Recall the continuous map $T_\alpha$ in the proof of
		\textbf{Lemma~\ref{lem:9-1}}. For $2\alpha-\pi\leq\theta\leq\pi$ we have
		\begin{align*}
			T_\alpha(r e_\theta)=r e_{\alpha+|\theta-\alpha|},\qquad
			W_\alpha(T_\alpha X)=W_\alpha(X).
		\end{align*}
		These formulas hold at the origin as well. Hence
		$\gamma_{24}(t)=T_\alpha\zeta(t_0t)$ lies in $K$ and satisfies
		\begin{align*}
			\gamma_{24}(0)=P_2,\qquad \gamma_{24}(1)=P_4:=\rho e_\pi,\qquad
			W_\alpha(\gamma_{24}(t))>0\quad (0\leq t\leq1).
		\end{align*}
		\Needspace{7\baselineskip}
		Since $W_\alpha(r,\pi)<0$ for $R_*\leq r<1$, we have $\rho<R_*$.
		On the side $\theta=\alpha$ we meet $P_1$ before $P_2$ as $r$
		increases. On $\theta=\pi$ we meet $P_3$ before $P_4$ as $r$
		decreases. This order also holds when $P_4=0$.
		By \eqref{eqn:8-2}, the paths intersect, whereas $W_\alpha$ has
		opposite signs on them. This contradiction proves the assertion.
	\end{proof}
	
	\Needspace{13\baselineskip}
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=.95cm,y=.95cm,font=\small,
			frame/.style={draw=black!75,fill=black!3,line width=.65pt},
			pathone/.style={line width=1pt},
			pathtwo/.style={line width=1pt,dash pattern=on 3pt off 2pt}]
			\begin{scope}[shift={(0,2.12)}]
				\path[frame] (0,-2.12) arc[start angle=-90,end angle=90,radius=2.12] -- cycle;
				\coordinate (A) at (-62:2.12);
				\coordinate (B) at (2.12,0);
				\coordinate (C) at (62:2.12);
				\coordinate (D) at (0,0);
				\draw[pathone] (A) .. controls (1.43,-.63) and (.62,.72) .. (C);
				\draw[pathtwo] (B) -- (D);
				\fill (A) circle (1.7pt) node[below right] {$P_1$};
				\fill (B) circle (1.7pt) node[right] {$P_2$};
				\fill (C) circle (1.7pt) node[above right] {$P_3$};
				\fill (D) circle (1.7pt) node[left] {$P_4$};
				\node at (.40,1.14) {$H$};
			\end{scope}
			\begin{scope}[shift={(10,0)}]
				\path[frame] (0,0) -- (120:4.9) arc[start angle=120,end angle=180,radius=4.9] -- cycle;
				\coordinate (E) at (120:1.35);
				\coordinate (F) at (120:3.85);
				\coordinate (G) at (-4.15,0);
				\coordinate (I) at (-1.57,0);
				\draw[pathone] (E) .. controls (-1.5,.53) and (-3.25,1.47) .. (G);
				\draw[pathtwo] (F) .. controls (-2.65,1.9) and (-1.32,1.29) .. (I);
				\fill (E) circle (1.7pt) node[right] {$P_1$};
				\fill (F) circle (1.7pt) node[right] {$P_2$};
				\fill (G) circle (1.7pt) node[below] {$P_3$};
				\fill (I) circle (1.7pt) node[below] {$P_4$};
				\node[below] at (0,0) {$0$};
				\node at (-3.33,2.27) {$K$};
				\node[right] at (120:4.9) {$\theta=\alpha$};
				\node[below] at (-2.9,0) {$\theta=\pi$};
			\end{scope}
		\end{tikzpicture}
		\caption{The boundary points in \textbf{Lemma~\ref{lem:8-1}} (left)
			and \textbf{Proposition~\ref{prop:9-1}} (right). In both cases
			the solid path joins $P_1$ to $P_3$ and the dashed path joins
			$P_2$ to $P_4$. By \eqref{eqn:8-2} they must meet.}\label{fig:9-1}
	\end{figure}
	
	\section{Proof of \texorpdfstring{\textnormal{\textbf{Theorem~\ref{thm:1-1}}}}{Theorem 1.1}}\label{sec:10}
	
	By \textbf{Lemma~\ref{lem:2-1}}, if $u>0$ in $H$, then $M_+\leq M_-$.
	In order to obtain a contradiction, we shall prove that $M_+>M_-$.
	The test function below allows us to work on $B$ even if we do not
	know the regularity of the nodal line.
	
	\begin{lemma}\label{lem:10-1}
		If \eqref{eqn:3-1} holds and $u$ is chosen as in
		\textbf{Lemma~\ref{lem:8-1}}, then
		\begin{align}\label{eqn:10-1}
			\frac4q M_+\geq\int_{\Gamma_+}g^2\dd S,\qquad
			\frac4q(M_++M_-)=\int_{\partial B}g^2\dd S.
		\end{align}
	\end{lemma}
	
	\begin{proof}
		We apply the classical Pohozaev identity~\cite{Pohozaev} on $B$.
		Since $X\cdot\nu=1$ on $\partial B$ and the dimension is two,
		\begin{align*}
			\frac12\int_{\partial B}g^2\dd S
			=\frac12\int_{\partial B}(X\cdot\nu)(\partial_\nu u)^2\dd S
			=2\int_B F(u)=\frac2q(M_++M_-).
		\end{align*}
		
		To obtain the inequality for $M_+$, let $w=u^+$ in $B$ and
		extend $w\in H^1_0(B)$ by zero to $\R^2$. For $0<t<1$, let's define
		\begin{align*}
			w_t(X)=w(X/t),\qquad
			\nabla w_t(X)=t^{-1}\nabla w(X/t)\quad\textnormal{a.e.}
		\end{align*}
		We have $w_t\in H^1_0(B)$, since $w_t$ vanishes for $|X|\geq t$.
		We claim that
		\begin{align}\label{eqn:10-2}
			u^-w_t=0,\qquad \nabla u^-\cdot\nabla w_t=0
			\qquad\textnormal{a.e. in }B.
		\end{align}
		Indeed, suppose $u(r,\theta)<0$ and $r<t$.
		Except on the $x$-axis, by \eqref{eqn:8-3} and evenness in $y$
		we may take $\pi/2<\theta<\pi$. Since $r<r/t<1$,
		\textbf{Proposition~\ref{prop:9-1}} implies
		\begin{align*}
			u(r/t,\theta)\leq0,\qquad w_t(r,\theta)=0.
		\end{align*}
		Hence $w_t=0$ a.e. on $\{u<0\}$, and its weak
		gradient vanishes there. On $\{u\geq0\}$ we use
		$\nabla u^-=-\ind_{\{u<0\}}\nabla u$ a.e.
		This proves \eqref{eqn:10-2}.
		
		Testing \eqref{eqn:1-1} with $w_t$ and using
		$u=w-u^-$, we obtain
		\begin{align*}
			\int_B\nabla w\cdot\nabla w_t
			&=\int_B\nabla u\cdot\nabla w_t
			=\int_B f(u)w_t=\int_B w^{q-1}w_t,\\
			\int_B|\nabla w_t|^2\dd X
			&=t^{-2}\int_{tB}|\nabla w(X/t)|^2\dd X
			=\int_B|\nabla w|^2=M_+ .
		\end{align*}
		In the last line the Jacobian $t^2$ cancels $t^{-2}$.
		On $H\setminus tH$ we have $w=u$ and $w_t=0$. Hence
		\begin{align}\label{eqn:10-3}
			\int_{H\setminus tH}|\nabla u|^2
			&\leq\int_B|\nabla w-\nabla w_t|^2\notag\\
			&=2M_+-2\int_B w^{q-1}w_t=2\int_B w^{q-1}(w-w_t).
		\end{align}
		
		We divide \eqref{eqn:10-3} by $1-t$. Since $\nabla u$ is
		continuous on $\overline B$ and $u_\theta(1,\theta)=0$, we have
		\begin{align*}
			\lim_{t\uparrow1}\frac1{1-t}\int_{H\setminus tH}|\nabla u|^2
			&=\lim_{t\uparrow1}\int_{-\pi/2}^{\pi/2}
			\frac1{1-t}\int_t^1|\nabla u(r,\theta)|^2 r\dd r\dd\theta\\
			&=\int_{-\pi/2}^{\pi/2}g(\theta)^2\dd\theta
			=\int_{\Gamma_+}g^2\dd S .
		\end{align*}
		To compute the other limit, let $a=w^{q-1}$. For $0<t\leq1$,
		with $w_1=w$, let's define
		\begin{align*}
			\mathcal I(t)=\int_B a(X)w_t(X)\dd X
			=t^2\int_B a(tY)w(Y)\dd Y,\qquad \mathcal I(1)=M_+ .
		\end{align*}
		Since $q>2$, the function $s\mapsto(s^+)^{q-1}$ is $C^1$ on
		$\R$. Hence $a\in C^1(\overline B)$ and
		\begin{align*}
			\nabla a=(q-1)w^{q-2}\nabla u,\qquad
			w\nabla a=\frac{q-1}q\nabla(w^q).
		\end{align*}
		Since $a$ and $\nabla a$ are bounded, we may differentiate under
		the integral from the left at $t=1$. As $w=0$ on $\partial B$
		and $\operatorname{div}Y=2$, we obtain
		\begin{align*}
			\mathcal I'_-(1)&=2M_++\int_B w(Y)Y\cdot\nabla a(Y)\dd Y\\
			&=2M_++\frac{q-1}q\int_B Y\cdot\nabla(w^q)\dd Y
			=2M_+-\frac{2(q-1)}q M_+=\frac2q M_+,\\
			\lim_{t\uparrow1}\frac2{1-t}\int_B w^{q-1}(w-w_t)
			&=2\lim_{t\uparrow1}\frac{\mathcal I(1)-\mathcal I(t)}{1-t}=\frac4q M_+ .
		\end{align*}
		This proves the inequality in \eqref{eqn:10-1}.
	\end{proof}
	
	\Needspace{19\baselineskip}
	\begin{proof}[Proof of \textbf{Theorem~\ref{thm:1-1}}]
		Let $u\in\mathcal M$ be arbitrary, with axes as in \eqref{eqn:2-8}.
		Suppose that \eqref{eqn:3-1} holds. We choose the sign and rotation as in
		\textbf{Lemma~\ref{lem:8-1}}. By \eqref{eqn:8-4} and \eqref{eqn:10-1},
		we have
		\begin{align*}
			\frac2q(M_+-M_-)
			=\frac4q M_+-\frac12\int_{\partial B}g^2\dd S
			\geq\int_{\Gamma_+}g^2\dd S-\frac12\int_{\partial B}g^2\dd S>0.
		\end{align*}
		Since $u>0$ in $H$, by \eqref{eqn:2-7} we have $M_+\leq M_-$,
		a contradiction. By the observation before \eqref{eqn:3-1},
		we must have $W\equiv0$. Hence $u(0,y)=0$ for $|y|<1$.
		For $X=(x,y)\in H$, by \eqref{eqn:2-9},
		\begin{align*}
			2u(X)=u(X)-u(RX)>0.
		\end{align*}
		By oddness, $u<0$ on $RH$ and the interior zeros of $u$
		form the diameter $x=0$. Let $w=u|_H$. Since $u=0$ on
		$\partial H$, the trace theorem yields $w\in H^1_0(H)$.
		For $\varphi\in H^1_0(H)$, its zero extension $\varphi_0$
		belongs to $H^1_0(B)$. Hence
		\begin{align*}
			\int_H(\nabla w\cdot\nabla\varphi-w^p\varphi)
			=J_B'(u)\varphi_0=0 .
		\end{align*}
		This proves that $w$ is a positive solution of \eqref{eqn:1-2}. Since $v$ is
		a positive ground state and $U\in\mathcal N$ by
		\textbf{Section~\ref{sec:2}}, odd reflection yields
		\begin{align*}
			2J_H(v)\leq2J_H(w)=J_B(u)=c_{\mathrm{nod}}\leq J_B(U)=2J_H(v).
		\end{align*}
		Hence $w$ is also a positive ground state. By uniqueness in
		\textbf{Section~\ref{sec:2}}, $w=v$ and therefore $u=U$ in $B$.
		Undoing the rotation and the change of sign, we obtain
		$u=T_{\sigma,A}U$ for some $\sigma=\pm1$ and $A\in SO(2)$.
		Conversely, $J_B(U)=c_{\mathrm{nod}}$ and $U\in\mathcal N$,
		so \eqref{eqn:2-1} implies $T_{\sigma,A}U\in\mathcal M$ for
		every $\sigma=\pm1$ and $A\in SO(2)$.
		Since $\int_H v^q=M_H$ and $2J_H(v)=(q-2)M_H/q$ by
		\textbf{Section~\ref{sec:2}}, we conclude that
		\begin{equation*}
			\mathcal M=\{\sigma U\circ A:\sigma=\pm1,\ A\in SO(2)\},\qquad
			c_{\mathrm{nod}}=\frac{q-2}{q}M_H=\frac{p-1}{p+1}\int_H v^{p+1}.\qedhere
		\end{equation*}
	\end{proof}
	
		\smallskip
	\noindent\textbf{Declaration of AI usage.}
	ChatGPT 6.3 Astra was used to help explore the proof.
	ChatGPT also helped combine the arguments and edit the exposition.
	The author takes full responsibility for the contents of the paper.

\end{document}